\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,footskip=24pt]{geometry}
\usepackage{booktabs,array,needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{patterns,shapes.geometric}
\usepackage[colorlinks,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newtheorem*{remark*}{Remark}
\hypersetup{pdftitle={The Hollenbeck-Verbitsky (2010) conjecture is false},pdfauthor={Dave Goel}}
\newcommand{\Pp}{P_{+}}
\newcommand{\Pm}{P_{-}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\CHV}{C^{\rm HV}_{s,p}}
\newcommand{\Cst}{C^{*}_{s,p}}

\title{The Hollenbeck--Verbitsky (2010) conjecture is false}
\author{Dave Goel}
\date{}
\dedicatory{\upshape\small \href{https://doi.org/10.5281/zenodo.23728903}{October 30, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/LCTMJ.LJJIH}{mathpreprints.org/LCTMJ.LJJIH}}
\subjclass[2020]{Primary 42A50; Secondary 30H10, 31C10, 32U05, 65G20}
\keywords{Riesz projection, best constants, plurisubharmonic minorants, computer-assisted proof}

\usepackage{enumitem}
\usepackage{xurl}
\begin{document}
\begin{abstract}
Let $\Pp$ and $\Pm$ be the analytic and co-analytic projections on the unit circle. Hollenbeck and Verbitsky (2010) conjectured that for $1<p<2$ and $0<s<\sec^2(\pi/(2p))$ the
best constant in $\|(|\Pp f|^s+|\Pm f|^s)^{1/s}\|_p\le C\|f\|_p$ is $2^{1/s}/(2\cos(\pi/(2p)))$. The conjecture was proved
for $1<p\le4/3$, and for $4/3<p<2$ when $s\le p/(p-1)$. We show that for every $p\in(4/3,2)$ it fails for all $s$ in an
interval of positive length ending at $\sec^2(\pi/(2p))$. For example, it fails at $p=3/2$, $s=3.98$, inside the
conjectured range $0<s<4$. Thus, for $1<p<2$, the conjecture holds on its whole range exactly when $p\le4/3$.
All earlier proofs for $1<p<2$ rest on a pointwise inequality in two variables. Melentijevi\'c observed that it fails at
$s=\sec^2(\pi/(2p))$ when $p>4/3$, and Jaguzovi\'c found a point where it fails at $p=3/2$, $s=4$. We prove that for $s\le\sec^2(\pi/(2p))$ every failure of this pointwise inequality yields a function $f$ that
violates the conjectured bound, so that the conjectured constant is the best one if and only if $s\le s_0(p)$, the
largest $s$ for which the pointwise inequality holds. We give an explicit counterexample and certified bounds for $s_0(p)$ at six values of $p$.\footnotemark[2]
\end{abstract}
\maketitle
\thispagestyle{empty}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_hollenbeck-verbitsky-2010-conjecture/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-10-30, 13:37 UTC} --- v5.82: \href{https://doi.org/10.5281/zenodo.23728903}{doi:10.5281/zenodo.23728903} (latest \href{https://doi.org/10.5281/zenodo.23728902}{23728902})
\item \textbf{2026-12-06, 18:29 UTC} --- v6.00: \href{https://doi.org/10.5281/zenodo.24901098}{doi:10.5281/zenodo.24901098}
\item \textbf{2026-12-06, 22:53 UTC} --- v6.06: \href{https://doi.org/10.5281/zenodo.24908452}{doi:10.5281/zenodo.24908452}
\item \textbf{2026-12-20, 18:43 UTC} --- v7: \href{https://doi.org/10.5281/zenodo.25459319}{doi:10.5281/zenodo.25459319} $\cdot$ \href{https://github.com/david44hello/paper_hollenbeck-verbitsky-2010-conjecture/tree/v7}{GitHub v7}
\item \textbf{2026-12-23, 04:20 UTC} --- v8: \href{https://doi.org/10.5281/zenodo.25551574}{doi:10.5281/zenodo.25551574} $\cdot$ \href{https://github.com/david44hello/paper_hollenbeck-verbitsky-2010-conjecture/tree/v8}{GitHub v8}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_hollenbeck-verbitsky-2010-conjecture/tree/v5.73/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-06-000060&version=1} ). 3 of 9 checked statements are proved unconditionally (Lemma~2, Proposition~5 without its values at $p=3/2$, with Remark~6, and the enclosure in~Proposition~7), and 6 (Theorems~A and~B, Propositions~4 and~14, Corollary~9, and the violation in~Proposition~8) are proved from the value of one integral that the programs of this paper enclose, for~Proposition~8, and, for the other five, from Cole's theorem in the form of~Theorem~2.1 of Hollenbeck, Kalton, and Verbitsky~\cite{HKV2003}, the only input of~Theorem~A, Proposition~4, and Corollary~9, from the bounds of Hollenbeck and Verbitsky~\cite{HV2000} and of Melentijevi\'c and Markovi\'c~\cite{MM2022}, for~Proposition~14 and Theorem~B, and from Equation~37 of Melentijevi\'c~\cite{Mel2023} and Equation~2 of Jaguzovi\'c~\cite{Jag2026}, for the threshold in~Theorem~B, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Lemmas~1 and~3, Propositions~10, 11, and~13, and the certified bounds for $s_0(p)$ are not formalized as stated.}
\setcounter{footnote}{2}

\section{Introduction}

We show that the conjecture of Hollenbeck and Verbitsky \cite{HV2010} on the best constant in an inequality for the
analytic and co-analytic projections is false for every $p\in(4/3,2)$.

Let $\T$ be the unit circle. For $f\in L^p(\T)$ with Fourier series $\sum_n \hat f(n)e^{in\theta}$, let
$\Pp f=\sum_{n\ge0}\hat f(n)e^{in\theta}$ and $\Pm f=f-\Pp f$ be its analytic and co-analytic projections. Hollenbeck and Verbitsky proved the conjecture of Gohberg and
Krupnik \cite{GK1968} that the norm of the Riesz projection $\Pp$ on $L^p(\T)$ is $1/\sin(\pi/p)$ \cite{HV2000}. In \cite{HV2010} they asked for the best constant
$\Cst$ in
\begin{equation}\label{eq:HV}
\big\|(|\Pp f|^s+|\Pm f|^s)^{1/s}\big\|_{L^p(\T)}\le C\,\|f\|_{L^p(\T)}
\end{equation}
and conjectured that $\Cst=\CHV$ for $1<p<2$, $0<s<\sec^2\frac{\pi}{2p}$, and for $p>2$, $0<s<\csc^2\frac{\pi}{2p}$, where
$\CHV=2^{1/s}/(2\cos\frac{\pi}{2p})$ if $p<2$ and $\CHV=2^{1/s}/(2\sin\frac{\pi}{2p})$ if $p>2$. We use these formulas to define $\CHV$ for every $s>0$ (see \cite[(5), (6)]{Mel2023}).

The lower bound $\Cst\ge\CHV$ is proved in \cite[Sec.~2]{MM2022}, and the question is when equality holds. For $s=2$ it
holds for all $p$, by a theorem of Kalaj \cite{Kalaj2019}, and Melentijevi\'c and Markovi\'c \cite[Thm.~1.1]{MM2022}
extended it to $p\ge2$, $s\le p$, and to $1<p<2$ with $s\le4$ or $s\le2$ according as $p\le5/4$ or $p>5/4$. In
\cite[Thm.~1]{Mel2023} Melentijevi\'c settled the case $p\ge2$ on the whole range, found $\Cst$ for $p\ge2$ and
$s>\csc^2\frac{\pi}{2p}$, where it exceeds $2^{1/s}/(2\sin\frac{\pi}{2p})$ \cite[Thm.~1, (8)]{Mel2023}, and proved
equality for $1<p\le4/3$ and $s\le\sec^2\frac{\pi}{2p}$ \cite[Thm.~1, (10)]{Mel2023}. For $4/3<p<2$, equality for
$s\le p/(p-1)$ is due to Jaguzovi\'c \cite[Thm.~1]{Jag2026}, who builds on \cite[Subsec.~4.1]{MM2022}. The conjecture
thus remained open for $4/3<p<2$, $p/(p-1)<s<\sec^2\frac{\pi}{2p}$, a range we call the \emph{open window}.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[>=stealth, font=\small]
  \definecolor{openWhite}{RGB}{254,254,254}    %
  \definecolor{priorGreen}{RGB}{190,224,192}   %
  \definecolor{newGreen}{RGB}{96,168,106}      %
  \definecolor{failRed}{RGB}{202,60,60}        %

  \begin{scope}[shift={(0.0, 6.45)}]
    \draw[black!30, rounded corners=3pt, fill=white] (-0.55, -0.18) rectangle (13.55, 1.32);

    \fill[priorGreen, draw=green!45!black, thin] (-0.30, 0.90) rectangle (0.16, 1.16);
    \node[right, font=\scriptsize] at (0.24, 1.03) {Holds (prior literature: \cite{Mel2023}, \cite{Jag2026})};

    \fill[newGreen, draw=green!40!black, thick] (6.45, 0.90) rectangle (6.91, 1.16);
    \node[right, font=\scriptsize] at (6.99, 1.03) {\textbf{NEW:} Certified holds (Prop.~\ref{prop:cells}, 140 cells)};

    \fill[failRed!42, draw=failRed!85!black, thick] (-0.30, 0.44) rectangle (0.16, 0.70);
    \fill[pattern=north east lines, pattern color=failRed!85!black] (-0.30, 0.44) rectangle (0.16, 0.70);
    \node[right, font=\scriptsize] at (0.24, 0.57) {\textbf{NEW: FAILS} (Thm.~\ref{thm:A}, Prop.~\ref{prop:falsecells})};

    \fill[openWhite, draw=black!55, dashed] (6.45, 0.44) rectangle (6.91, 0.70);
    \node[right, font=\scriptsize] at (6.99, 0.57) {Open / narrow $s_0(p)$ band (Thm.~\ref{thm:B})};

    \fill[black] (-0.07, 0.11) circle (1.9pt);
    \node[right, font=\scriptsize] at (0.24, 0.11) {Certified threshold bracket $s_0(p)$ (Prop.~\ref{prop:bracket})};

    \node[star, star points=5, star point ratio=2.1, fill=failRed!90!black, draw=black, inner sep=1.15pt] at (6.68, 0.11) {};
    \node[right, font=\scriptsize] at (6.99, 0.11) {Explicit counterexample at $(\frac{3}{2},3.98)$ (Prop.~\ref{prop:explicit})};
  \end{scope}

  \begin{scope}[shift={(0.0, 0.0)}]
    \node[above, font=\bfseries\small] at (2.775, 5.730) {BEFORE (Prior Literature)};

    \fill[openWhite] (1.850, 1.200) rectangle (5.550, 4.950);

    \fill[priorGreen] (0, 0) rectangle (1.850, 4.950);
    \fill[priorGreen] (1.850, 0) rectangle (5.550, 1.200);

    \draw[green!40!black, thick] (1.850, 0) -- (1.850, 4.950);
    \draw[green!40!black, thick] (1.850, 1.200) -- (5.550, 1.200);
    \draw[black!55, dashed, thick] (1.850, 1.200) rectangle (5.550, 4.950);

    \node[align=center, font=\scriptsize, text=green!22!black] at (0.925, 2.772) {%
      \textbf{Holds}\\[2pt]
      all $s \le$\\[1pt]
      $\sec^2\!\frac{\pi}{2p}$\\[3pt]
      \cite{Mel2023}};

    \node[align=center, font=\scriptsize, text=green!22!black] at (3.700, 0.600) {%
      \textbf{Holds} ($s \le \frac{p}{p-1}$) \cite{Jag2026}};

    \node[align=center, font=\footnotesize, text=black!85] at (3.700, 3.075) {%
      \textbf{OPEN WINDOW}\\[3pt]
      $\frac{p}{p-1} < s < \sec^2\!\frac{\pi}{2p}$\\[4pt]
      {\scriptsize undecided;}\\[-1pt]
      {\scriptsize expected to hold \cite{Jag2026}}};

    \draw[black!85, thick] (0, 0) rectangle (5.550, 4.950);
    \draw[black!70, thin] (0.000,0) -- (0.000,-0.11);
    \node[below, font=\footnotesize] at (0.000,-0.11) {1};
    \draw[black!70, thin] (1.850,0) -- (1.850,-0.11);
    \node[below, font=\footnotesize] at (1.850,-0.11) {$\frac{4}{3}$};
    \draw[black!70, thin] (2.775,0) -- (2.775,-0.11);
    \node[below, font=\footnotesize] at (2.775,-0.11) {1.5};
    \draw[black!70, thin] (3.885,0) -- (3.885,-0.11);
    \node[below, font=\footnotesize] at (3.885,-0.11) {1.7};
    \draw[black!70, thin] (4.995,0) -- (4.995,-0.11);
    \node[below, font=\footnotesize] at (4.995,-0.11) {1.9};
    \draw[black!70, thin] (5.550,0) -- (5.550,-0.11);
    \node[below, font=\footnotesize] at (5.550,-0.11) {2};
    \draw[black!70, thin] (0,1.200) -- (-0.11,1.200);
    \node[left, font=\footnotesize] at (-0.11,1.200) {0};
    \draw[black!70, thin] (0,2.138) -- (-0.11,2.138);
    \node[left, font=\footnotesize] at (-0.11,2.138) {0.25};
    \draw[black!70, thin] (0,3.075) -- (-0.11,3.075);
    \node[left, font=\footnotesize] at (-0.11,3.075) {0.5};
    \draw[black!70, thin] (0,4.013) -- (-0.11,4.013);
    \node[left, font=\footnotesize] at (-0.11,4.013) {0.75};
    \draw[black!70, thin] (0,4.950) -- (-0.11,4.950);
    \node[left, font=\footnotesize] at (-0.11,4.950) {1};

    \node[below, font=\small] at (2.775, -0.60) {exponent $p \in (1, 2)$};
    \node[rotate=90, above, align=center, font=\footnotesize] at (-0.85, 3.075) {%
      normalized window position $u$\\[-1pt]
      {\scriptsize $0 = p/(p-1)$,\quad $1 = \sec^2(\pi/(2p))$}};
    \node[left, font=\scriptsize, text=green!25!black] at (-0.14, 0.600) {$s\!\le\!\frac{p}{p-1}$};
  \end{scope}

  \draw[->, very thick, black!80] (5.830, 2.475) -- (7.170, 2.475);
  \node[above, align=center, font=\scriptsize\bfseries] at (6.500, 2.555) {Thms.\ A, B};
  \node[below, align=center, font=\scriptsize] at (6.500, 2.395) {Props.\ 8--13};

  \begin{scope}[shift={(7.450, 0.0)}]
    \node[above, font=\bfseries\small] at (2.775, 5.730) {AFTER (This Paper)};

    \begin{scope}
      \clip (0, 0) rectangle (5.550, 4.950);

      \fill[openWhite] (1.850, 1.200) rectangle (5.550, 4.950);

      \fill[priorGreen] (0, 0) rectangle (1.850, 4.950);
      \fill[priorGreen] (1.850, 0) rectangle (5.550, 1.200);

      \fill[newGreen] (1.850,1.200) -- (1.850,4.400) -- (1.878,4.575) -- (1.878,4.401) -- (1.905,4.575) -- (1.905,4.402) -- (1.933,4.575) -- (1.933,4.402) -- (1.960,4.575) -- (1.960,4.403) -- (1.988,4.575) -- (1.988,4.404) -- (2.016,4.575) -- (2.016,4.404) -- (2.043,4.575) -- (2.043,4.405) -- (2.071,4.575) -- (2.071,4.405) -- (2.098,4.575) -- (2.098,4.406) -- (2.126,4.575) -- (2.126,4.406) -- (2.153,4.575) -- (2.153,4.407) -- (2.181,4.575) -- (2.181,4.407) -- (2.209,4.575) -- (2.209,4.408) -- (2.236,4.575) -- (2.236,4.408) -- (2.264,4.575) -- (2.264,4.408) -- (2.291,4.575) -- (2.291,4.408) -- (2.319,4.575) -- (2.319,4.409) -- (2.347,4.575) -- (2.347,4.409) -- (2.374,4.575) -- (2.374,4.409) -- (2.402,4.575) -- (2.402,4.409) -- (2.429,4.575) -- (2.429,4.409) -- (2.457,4.575) -- (2.457,4.409) -- (2.485,4.575) -- (2.485,4.409) -- (2.512,4.575) -- (2.512,4.409) -- (2.540,4.575) -- (2.540,4.409) -- (2.567,4.575) -- (2.567,4.409) -- (2.595,4.575) -- (2.595,4.409) -- (2.622,4.575) -- (2.622,4.409) -- (2.650,4.575) -- (2.650,4.409) -- (2.678,4.575) -- (2.678,4.408) -- (2.705,4.575) -- (2.705,4.408) -- (2.733,4.575) -- (2.733,4.408) -- (2.760,4.575) -- (2.760,4.408) -- (2.788,4.575) -- (2.788,4.407) -- (2.816,4.575) -- (2.816,4.407) -- (2.843,4.575) -- (2.843,4.407) -- (2.871,4.575) -- (2.871,4.406) -- (2.898,4.575) -- (2.898,4.406) -- (2.926,4.575) -- (2.926,4.405) -- (2.954,4.575) -- (2.954,4.405) -- (2.981,4.575) -- (2.981,4.404) -- (3.009,4.575) -- (3.009,4.403) -- (3.036,4.575) -- (3.036,4.403) -- (3.064,4.575) -- (3.064,4.402) -- (3.091,4.575) -- (3.091,4.401) -- (3.119,4.575) -- (3.119,4.401) -- (3.147,4.575) -- (3.147,4.400) -- (3.174,4.575) -- (3.174,4.399) -- (3.202,4.575) -- (3.202,4.398) -- (3.229,4.575) -- (3.229,4.397) -- (3.257,4.575) -- (3.257,4.396) -- (3.285,4.575) -- (3.285,4.031) -- (3.312,4.200) -- (3.312,4.030) -- (3.340,4.200) -- (3.340,4.029) -- (3.367,4.200) -- (3.367,4.027) -- (3.395,4.200) -- (3.395,4.026) -- (3.422,4.200) -- (3.422,4.025) -- (3.450,4.200) -- (3.450,4.024) -- (3.478,4.200) -- (3.478,4.023) -- (3.505,4.200) -- (3.505,4.021) -- (3.533,4.200) -- (3.533,4.020) -- (3.560,4.200) -- (3.560,4.018) -- (3.588,4.200) -- (3.588,4.017) -- (3.616,4.200) -- (3.616,4.015) -- (3.643,4.200) -- (3.643,4.014) -- (3.671,4.200) -- (3.671,4.012) -- (3.698,4.200) -- (3.698,4.010) -- (3.726,4.200) -- (3.726,4.008) -- (3.754,4.200) -- (3.754,4.007) -- (3.781,4.200) -- (3.781,4.005) -- (3.809,4.200) -- (3.809,4.003) -- (3.836,4.200) -- (3.836,4.000) -- (3.864,4.200) -- (3.864,3.998) -- (3.891,4.200) -- (3.891,3.996) -- (3.919,4.200) -- (3.919,3.994) -- (3.947,4.200) -- (3.947,3.445) -- (3.974,3.637) -- (3.974,3.443) -- (4.002,3.637) -- (4.002,3.440) -- (4.029,3.637) -- (4.029,3.438) -- (4.057,3.637) -- (4.057,3.435) -- (4.085,3.637) -- (4.085,3.432) -- (4.112,3.637) -- (4.112,3.429) -- (4.140,3.637) -- (4.140,3.426) -- (4.167,3.637) -- (4.167,3.422) -- (4.195,3.637) -- (4.195,3.419) -- (4.223,3.637) -- (4.223,3.415) -- (4.250,3.637) -- (4.250,3.412) -- (4.278,3.637) -- (4.278,3.408) -- (4.305,3.637) -- (4.305,3.404) -- (4.333,3.637) -- (4.333,3.399) -- (4.360,3.637) -- (4.360,3.395) -- (4.388,3.637) -- (4.388,3.390) -- (4.416,3.637) -- (4.416,3.385) -- (4.443,3.637) -- (4.443,3.380) -- (4.471,3.637) -- (4.471,3.374) -- (4.498,3.637) -- (4.498,3.369) -- (4.526,3.637) -- (4.526,3.362) -- (4.554,3.637) -- (4.554,3.356) -- (4.581,3.637) -- (4.581,3.349) -- (4.609,3.637) -- (4.609,3.342) -- (4.636,3.637) -- (4.636,3.334) -- (4.664,3.637) -- (4.664,3.326) -- (4.692,3.637) -- (4.692,3.317) -- (4.719,3.637) -- (4.719,3.308) -- (4.747,3.637) -- (4.747,3.298) -- (4.774,3.637) -- (4.774,3.287) -- (4.802,3.637) -- (4.802,3.275) -- (4.829,3.637) -- (4.829,3.263) -- (4.857,3.637) -- (4.857,3.249) -- (4.885,3.637) -- (4.885,3.235) -- (4.912,3.637) -- (4.912,3.219) -- (4.940,3.637) -- (4.940,3.201) -- (4.967,3.637) -- (4.967,3.182) -- (4.995,3.637) -- (4.995,3.159) -- (5.023,3.637) -- (5.023,3.135) -- (5.050,3.637) -- (5.050,3.109) -- (5.078,3.637) -- (5.078,3.080) -- (5.106,3.637) -- (5.106,3.047) -- (5.134,3.637) -- (5.134,3.010) -- (5.161,3.637) -- (5.161,2.968) -- (5.189,3.637) -- (5.189,2.919) -- (5.217,3.637) -- (5.217,2.861) -- (5.245,3.637) -- (5.245,2.794) -- (5.272,3.637) -- (5.272,2.712) -- (5.300,3.637) -- (5.300,2.613) -- (5.328,3.637) -- (5.328,2.489) -- (5.356,3.637) -- (5.356,2.329) -- (5.383,3.637) -- (5.383,2.116) -- (5.411,3.637) -- (5.411,1.818) -- (5.439,3.637) -- (5.439,3.182) -- (5.445,3.637) -- (5.445,3.158) -- (5.450,3.637) -- (5.450,3.131) -- (5.456,3.637) -- (5.456,3.102) -- (5.461,3.637) -- (5.461,3.069) -- (5.467,3.637) -- (5.467,3.031) -- (5.472,3.637) -- (5.472,2.988) -- (5.478,3.637) -- (5.478,2.939) -- (5.483,3.636) -- (5.483,2.881) -- (5.489,3.636) -- (5.489,2.813) -- (5.494,3.637) -- (5.494,1.200) -- cycle;

      \fill[failRed!42] (2.540,4.950) -- (2.540,4.927) -- (2.567,4.927) -- (2.567,4.925) -- (2.595,4.925) -- (2.595,4.924) -- (2.622,4.923) -- (2.622,4.922) -- (2.650,4.921) -- (2.650,4.889) -- (2.678,4.888) -- (2.678,4.885) -- (2.705,4.884) -- (2.705,4.881) -- (2.733,4.879) -- (2.733,4.877) -- (2.760,4.875) -- (2.760,4.872) -- (2.788,4.870) -- (2.788,4.868) -- (2.816,4.866) -- (2.816,4.863) -- (2.843,4.861) -- (2.843,4.858) -- (2.871,4.856) -- (2.871,4.854) -- (2.898,4.851) -- (2.898,4.849) -- (2.926,4.846) -- (2.926,4.790) -- (2.954,4.786) -- (2.954,4.782) -- (2.981,4.777) -- (2.981,4.774) -- (3.009,4.769) -- (3.009,4.766) -- (3.036,4.761) -- (3.036,4.757) -- (3.064,4.752) -- (3.064,4.749) -- (3.091,4.743) -- (3.091,4.740) -- (3.119,4.734) -- (3.119,4.731) -- (3.147,4.725) -- (3.147,4.722) -- (3.174,4.715) -- (3.174,4.713) -- (3.202,4.706) -- (3.202,4.703) -- (3.229,4.696) -- (3.229,4.693) -- (3.257,4.686) -- (3.257,4.684) -- (3.285,4.676) -- (3.285,4.674) -- (3.312,4.666) -- (3.312,4.663) -- (3.340,4.655) -- (3.340,4.653) -- (3.367,4.645) -- (3.367,4.643) -- (3.395,4.634) -- (3.395,4.632) -- (3.422,4.623) -- (3.422,4.621) -- (3.450,4.612) -- (3.450,4.610) -- (3.478,4.601) -- (3.478,4.529) -- (3.505,4.517) -- (3.505,4.515) -- (3.533,4.503) -- (3.533,4.501) -- (3.560,4.489) -- (3.560,4.487) -- (3.588,4.474) -- (3.588,4.473) -- (3.616,4.460) -- (3.616,4.459) -- (3.643,4.445) -- (3.643,4.444) -- (3.671,4.430) -- (3.671,4.430) -- (3.698,4.415) -- (3.698,4.415) -- (3.726,4.400) -- (3.726,4.400) -- (3.754,4.384) -- (3.754,4.385) -- (3.781,4.369) -- (3.781,4.371) -- (3.809,4.354) -- (3.809,4.357) -- (3.836,4.339) -- (3.836,4.343) -- (3.864,4.325) -- (3.864,4.329) -- (3.891,4.311) -- (3.891,4.316) -- (3.919,4.297) -- (3.919,4.303) -- (3.947,4.284) -- (3.947,4.290) -- (3.974,4.270) -- (3.974,4.278) -- (4.002,4.258) -- (4.002,4.266) -- (4.029,4.245) -- (4.029,4.254) -- (4.057,4.232) -- (4.057,4.242) -- (4.085,4.220) -- (4.085,4.231) -- (4.112,4.208) -- (4.112,4.220) -- (4.140,4.197) -- (4.140,4.209) -- (4.167,4.185) -- (4.167,4.198) -- (4.195,4.174) -- (4.195,4.188) -- (4.223,4.163) -- (4.223,4.178) -- (4.250,4.152) -- (4.250,4.168) -- (4.278,4.141) -- (4.278,4.158) -- (4.305,4.131) -- (4.305,4.148) -- (4.333,4.121) -- (4.333,4.139) -- (4.360,4.111) -- (4.360,4.130) -- (4.388,4.101) -- (4.388,4.121) -- (4.416,4.091) -- (4.416,4.112) -- (4.443,4.081) -- (4.443,4.103) -- (4.471,4.072) -- (4.471,4.095) -- (4.498,4.063) -- (4.498,4.087) -- (4.526,4.053) -- (4.526,4.079) -- (4.554,4.045) -- (4.554,4.071) -- (4.581,4.036) -- (4.581,4.063) -- (4.609,4.027) -- (4.609,4.056) -- (4.636,4.019) -- (4.636,4.048) -- (4.664,4.010) -- (4.664,4.041) -- (4.692,4.002) -- (4.692,4.034) -- (4.719,3.994) -- (4.719,4.028) -- (4.747,3.986) -- (4.747,4.021) -- (4.774,3.978) -- (4.774,4.015) -- (4.802,3.970) -- (4.802,4.009) -- (4.829,3.963) -- (4.829,4.003) -- (4.857,3.955) -- (4.857,3.997) -- (4.885,3.948) -- (4.885,3.992) -- (4.912,3.940) -- (4.912,3.987) -- (4.940,3.933) -- (4.940,3.982) -- (4.967,3.926) -- (4.967,3.977) -- (4.995,3.919) -- (4.995,3.974) -- (5.023,3.912) -- (5.023,3.970) -- (5.050,3.905) -- (5.050,3.966) -- (5.078,3.898) -- (5.078,3.964) -- (5.106,3.892) -- (5.106,4.126) -- (5.134,4.063) -- (5.134,4.125) -- (5.161,4.057) -- (5.161,4.124) -- (5.189,4.052) -- (5.189,4.124) -- (5.217,4.047) -- (5.217,4.126) -- (5.245,4.042) -- (5.245,4.127) -- (5.272,4.036) -- (5.272,4.131) -- (5.300,4.032) -- (5.300,4.136) -- (5.328,4.026) -- (5.328,4.145) -- (5.356,4.022) -- (5.356,4.157) -- (5.383,4.017) -- (5.383,4.434) -- (5.411,4.325) -- (5.411,4.453) -- (5.439,4.323) -- (5.439,3.876) -- (5.445,3.817) -- (5.445,3.877) -- (5.450,3.816) -- (5.450,3.883) -- (5.456,3.818) -- (5.456,3.886) -- (5.461,3.817) -- (5.461,3.889) -- (5.467,3.816) -- (5.467,3.893) -- (5.472,3.815) -- (5.472,3.898) -- (5.478,3.815) -- (5.478,4.076) -- (5.483,4.002) -- (5.483,4.082) -- (5.489,4.001) -- (5.489,4.089) -- (5.494,4.001) -- (5.494,4.950) -- cycle;
      \fill[pattern=north east lines, pattern color=failRed!85!black] (2.540,4.950) -- (2.540,4.927) -- (2.567,4.927) -- (2.567,4.925) -- (2.595,4.925) -- (2.595,4.924) -- (2.622,4.923) -- (2.622,4.922) -- (2.650,4.921) -- (2.650,4.889) -- (2.678,4.888) -- (2.678,4.885) -- (2.705,4.884) -- (2.705,4.881) -- (2.733,4.879) -- (2.733,4.877) -- (2.760,4.875) -- (2.760,4.872) -- (2.788,4.870) -- (2.788,4.868) -- (2.816,4.866) -- (2.816,4.863) -- (2.843,4.861) -- (2.843,4.858) -- (2.871,4.856) -- (2.871,4.854) -- (2.898,4.851) -- (2.898,4.849) -- (2.926,4.846) -- (2.926,4.790) -- (2.954,4.786) -- (2.954,4.782) -- (2.981,4.777) -- (2.981,4.774) -- (3.009,4.769) -- (3.009,4.766) -- (3.036,4.761) -- (3.036,4.757) -- (3.064,4.752) -- (3.064,4.749) -- (3.091,4.743) -- (3.091,4.740) -- (3.119,4.734) -- (3.119,4.731) -- (3.147,4.725) -- (3.147,4.722) -- (3.174,4.715) -- (3.174,4.713) -- (3.202,4.706) -- (3.202,4.703) -- (3.229,4.696) -- (3.229,4.693) -- (3.257,4.686) -- (3.257,4.684) -- (3.285,4.676) -- (3.285,4.674) -- (3.312,4.666) -- (3.312,4.663) -- (3.340,4.655) -- (3.340,4.653) -- (3.367,4.645) -- (3.367,4.643) -- (3.395,4.634) -- (3.395,4.632) -- (3.422,4.623) -- (3.422,4.621) -- (3.450,4.612) -- (3.450,4.610) -- (3.478,4.601) -- (3.478,4.529) -- (3.505,4.517) -- (3.505,4.515) -- (3.533,4.503) -- (3.533,4.501) -- (3.560,4.489) -- (3.560,4.487) -- (3.588,4.474) -- (3.588,4.473) -- (3.616,4.460) -- (3.616,4.459) -- (3.643,4.445) -- (3.643,4.444) -- (3.671,4.430) -- (3.671,4.430) -- (3.698,4.415) -- (3.698,4.415) -- (3.726,4.400) -- (3.726,4.400) -- (3.754,4.384) -- (3.754,4.385) -- (3.781,4.369) -- (3.781,4.371) -- (3.809,4.354) -- (3.809,4.357) -- (3.836,4.339) -- (3.836,4.343) -- (3.864,4.325) -- (3.864,4.329) -- (3.891,4.311) -- (3.891,4.316) -- (3.919,4.297) -- (3.919,4.303) -- (3.947,4.284) -- (3.947,4.290) -- (3.974,4.270) -- (3.974,4.278) -- (4.002,4.258) -- (4.002,4.266) -- (4.029,4.245) -- (4.029,4.254) -- (4.057,4.232) -- (4.057,4.242) -- (4.085,4.220) -- (4.085,4.231) -- (4.112,4.208) -- (4.112,4.220) -- (4.140,4.197) -- (4.140,4.209) -- (4.167,4.185) -- (4.167,4.198) -- (4.195,4.174) -- (4.195,4.188) -- (4.223,4.163) -- (4.223,4.178) -- (4.250,4.152) -- (4.250,4.168) -- (4.278,4.141) -- (4.278,4.158) -- (4.305,4.131) -- (4.305,4.148) -- (4.333,4.121) -- (4.333,4.139) -- (4.360,4.111) -- (4.360,4.130) -- (4.388,4.101) -- (4.388,4.121) -- (4.416,4.091) -- (4.416,4.112) -- (4.443,4.081) -- (4.443,4.103) -- (4.471,4.072) -- (4.471,4.095) -- (4.498,4.063) -- (4.498,4.087) -- (4.526,4.053) -- (4.526,4.079) -- (4.554,4.045) -- (4.554,4.071) -- (4.581,4.036) -- (4.581,4.063) -- (4.609,4.027) -- (4.609,4.056) -- (4.636,4.019) -- (4.636,4.048) -- (4.664,4.010) -- (4.664,4.041) -- (4.692,4.002) -- (4.692,4.034) -- (4.719,3.994) -- (4.719,4.028) -- (4.747,3.986) -- (4.747,4.021) -- (4.774,3.978) -- (4.774,4.015) -- (4.802,3.970) -- (4.802,4.009) -- (4.829,3.963) -- (4.829,4.003) -- (4.857,3.955) -- (4.857,3.997) -- (4.885,3.948) -- (4.885,3.992) -- (4.912,3.940) -- (4.912,3.987) -- (4.940,3.933) -- (4.940,3.982) -- (4.967,3.926) -- (4.967,3.977) -- (4.995,3.919) -- (4.995,3.974) -- (5.023,3.912) -- (5.023,3.970) -- (5.050,3.905) -- (5.050,3.966) -- (5.078,3.898) -- (5.078,3.964) -- (5.106,3.892) -- (5.106,4.126) -- (5.134,4.063) -- (5.134,4.125) -- (5.161,4.057) -- (5.161,4.124) -- (5.189,4.052) -- (5.189,4.124) -- (5.217,4.047) -- (5.217,4.126) -- (5.245,4.042) -- (5.245,4.127) -- (5.272,4.036) -- (5.272,4.131) -- (5.300,4.032) -- (5.300,4.136) -- (5.328,4.026) -- (5.328,4.145) -- (5.356,4.022) -- (5.356,4.157) -- (5.383,4.017) -- (5.383,4.434) -- (5.411,4.325) -- (5.411,4.453) -- (5.439,4.323) -- (5.439,3.876) -- (5.445,3.817) -- (5.445,3.877) -- (5.450,3.816) -- (5.450,3.883) -- (5.456,3.818) -- (5.456,3.886) -- (5.461,3.817) -- (5.461,3.889) -- (5.467,3.816) -- (5.467,3.893) -- (5.472,3.815) -- (5.472,3.898) -- (5.478,3.815) -- (5.478,4.076) -- (5.483,4.002) -- (5.483,4.082) -- (5.489,4.001) -- (5.489,4.089) -- (5.494,4.001) -- (5.494,4.950) -- cycle;

      \draw[failRed!90!black, line width=2.2pt] (1.850, 4.925) -- (5.550, 4.925);

      \draw[black, densely dashed, semithick] (1.850, 4.950) -- (2.220,4.923) -- (2.775,4.790) -- (3.330,4.559) -- (3.885,4.243) -- (4.440,3.987) -- (4.995,3.803);
    \end{scope}

    \draw[green!40!black, thick] (1.850, 0) -- (1.850, 4.950);
    \draw[green!40!black, thick] (1.850, 1.200) -- (5.550, 1.200);

    \fill[black] (2.220,4.923) circle (1.75pt);
    \fill[black] (2.775,4.790) circle (1.75pt);
    \fill[black] (3.330,4.559) circle (1.75pt);
    \fill[black] (3.885,4.243) circle (1.75pt);
    \fill[black] (4.440,3.987) circle (1.75pt);
    \fill[black] (4.995,3.803) circle (1.75pt);

    \node[star, star points=5, star point ratio=2.1, fill=failRed!90!black, draw=black, inner sep=1.15pt] (expstar) at (2.775, 4.875) {};

    \node[font=\scriptsize, fill=white, inner sep=1.4pt, draw=black!55, rounded corners=1.2pt, anchor=west] (explbl) at (0.333, 5.350) {$(\frac{3}{2},3.98)$};
    \draw[->, semithick, black!85] (explbl.south east) -- (expstar.north west);

    \node[font=\scriptsize\bfseries, text=failRed!60!black, fill=white, inner sep=1.4pt, draw=failRed!80!black, rounded corners=1.2pt, anchor=east] (faillbl) at (5.661, 5.350) {FAILS {\normalfont (Thm.~\ref{thm:A}, Prop.~\ref{prop:falsecells})}};
    \draw[->, semithick, failRed!80!black] (4.607, 5.150) -- (4.607, 4.537);

    \node[align=center, font=\scriptsize, text=green!22!black] at (0.925, 2.772) {%
      \textbf{Holds}\\[2pt]
      all $s \le$\\[1pt]
      $\sec^2\!\frac{\pi}{2p}$\\[3pt]
      \cite{Mel2023}\\[4pt]
      \textbf{sharp} at $\frac{4}{3}$};

    \node[align=center, font=\scriptsize, text=green!22!black] at (3.700, 0.600) {%
      \textbf{Holds} ($s \le \frac{p}{p-1}$) \cite{Jag2026}};

    \node[align=center, font=\footnotesize\bfseries, text=green!14!black] at (3.663, 2.400) {%
      NEW: Holds\\[-1pt]
      {\scriptsize\normalfont (Prop.~\ref{prop:cells}, 140 cells)}};

    \draw[black!85, thick] (0, 0) rectangle (5.550, 4.950);
    \draw[black!70, thin] (0.000,0) -- (0.000,-0.11);
    \node[below, font=\footnotesize] at (0.000,-0.11) {1};
    \draw[black!70, thin] (1.850,0) -- (1.850,-0.11);
    \node[below, font=\footnotesize] at (1.850,-0.11) {$\frac{4}{3}$};
    \draw[black!70, thin] (2.775,0) -- (2.775,-0.11);
    \node[below, font=\footnotesize] at (2.775,-0.11) {1.5};
    \draw[black!70, thin] (3.885,0) -- (3.885,-0.11);
    \node[below, font=\footnotesize] at (3.885,-0.11) {1.7};
    \draw[black!70, thin] (4.995,0) -- (4.995,-0.11);
    \node[below, font=\footnotesize] at (4.995,-0.11) {1.9};
    \draw[black!70, thin] (5.550,0) -- (5.550,-0.11);
    \node[below, font=\footnotesize] at (5.550,-0.11) {2};
    \draw[black!70, thin] (0,1.200) -- (-0.11,1.200);
    \draw[black!70, thin] (0,2.138) -- (-0.11,2.138);
    \draw[black!70, thin] (0,3.075) -- (-0.11,3.075);
    \draw[black!70, thin] (0,4.013) -- (-0.11,4.013);
    \draw[black!70, thin] (0,4.950) -- (-0.11,4.950);

    \node[below, font=\small] at (2.775, -0.60) {exponent $p \in (1, 2)$};
  \end{scope}
\end{tikzpicture}
\caption{Visual summary of our disproof of the Hollenbeck--Verbitsky (2010) conjecture across $1<p<2$, using normalized window coordinates $u=(s-\frac{p}{p-1})/(\sec^2\frac{\pi}{2p}-\frac{p}{p-1})$ for $p>4/3$. \textbf{Left:} Prior literature proved the conjectured constant for $1<p\le 4/3$ (Melentijevi\'c~\cite{Mel2023}) and for $4/3<p<2$ with $s\le p/(p-1)$ (Jaguzovi\'c~\cite{Jag2026}), leaving the entire open window $0<u<1$ undecided. \textbf{Right:} For every $p\in(4/3,2)$ the conjecture fails near $u=1$ (Theorem~\ref{thm:A}, bold top rim), with explicit certified failure bands across 115 cells on $[997/684,1.99]$ (Proposition~\ref{prop:falsecells}, red hatched), six certified threshold brackets $s_-(p)\le s_0(p)<s_+(p)$ (Proposition~\ref{prop:bracket}, black dots; dashed curve joins $(4/3,1)$ and the six certified points), and an explicit closed-form counterexample at $(3/2,3.98)$ (Proposition~\ref{prop:explicit}, star). In the opposite direction, Proposition~\ref{prop:cells} certifies that the conjecture holds throughout the darker green 140-cell region (whose sawtooth profile reflects the piecewise-constant-$s$ cells in normalized $u$-coordinates); Theorem~\ref{thm:B} locates the sharp threshold $s_0(p)$ inside the narrow remaining transition band.}
\label{fig:overview}
\end{figure}

\begin{table}[t]
\centering
\caption{New results, and the best results before this paper.}\label{tab:new}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.436\textwidth}>{\raggedright\arraybackslash}p{0.436\textwidth}@{}}
\toprule
New result & Best result before this paper\\
\midrule
Conjecture false for every $p\in(4/3,2)$, for $s$ near $\sec^2\frac{\pi}{2p}$ (Theorem~\ref{thm:A}) & Undecided in the open
window; expected to hold \cite[Sec.~1]{Jag2026}\\ \addlinespace
Conjectured constant correct $\iff$ pointwise inequality \eqref{eq:two}, for $s\le\sec^2\frac{\pi}{2p}$ (Theorem~\ref{thm:B}) & \eqref{eq:HV} holds if and
only if a function $G$ on $\C^2$ (defined below) has a plurisubharmonic minorant that is nonnegative on $\{w=0\}$ \cite[Thm.~2.3]{HKV2003}; \eqref{eq:two}
known to be sufficient \cite{Mel2023,Jag2026}, not known to be necessary\\ \addlinespace
$3.9572\le s_0(3/2)<3.9575$, and bounds of similar accuracy at five other values of $p$ (Proposition~\ref{prop:bracket}) & $s_0(p)\ge p/(p-1)$ \cite[Thm.~1 and its proof in Sec.~2]{Jag2026};
$s_0(p)<\sec^2\frac{\pi}{2p}$ for $p>4/3$ stated in \cite[Sec.~8]{Mel2023}; \eqref{eq:two} fails at $(p,s)=(3/2,4)$
\cite[Sec.~1]{Jag2026}\\
\bottomrule
\end{tabular}
\end{table}

\needspace{6\baselineskip}
\begin{theorem}\label{thm:A}
For every $p\in(4/3,2)$ there is $s_1(p)<\sec^2\frac{\pi}{2p}$ such that \eqref{eq:HV} fails with $C=\CHV$ for all
$s\in[s_1(p),\sec^2\frac{\pi}{2p}]$.
\end{theorem}
\noindent Hence the conjecture of Hollenbeck and Verbitsky \cite{HV2010} is false. Together with
Melentijevi\'c's theorem \cite[Thm.~1]{Mel2023}, Theorem~\ref{thm:A} shows that for $1<p<2$ the conjecture holds on
its whole range of $s$ exactly when $p\le4/3$.
\begin{theorem}\label{thm:B}
Let $1<p<2$ and $0<s\le\sec^2\frac{\pi}{2p}$. Then \eqref{eq:HV} holds with $C=\CHV$ if and only if the pointwise inequality \eqref{eq:two} below holds,
that is, if and only if $s\le s_0(p)$, the largest $s$ for which \eqref{eq:two} holds.
\end{theorem}
\noindent That \eqref{eq:two} suffices was known \cite{Mel2023,Jag2026}, so what is new in Theorem~\ref{thm:B} is the converse. Figure~\ref{fig:overview} and Table~\ref{tab:new} compare both theorems and the bounds for $s_0(p)$ below with earlier work.
\begin{itemize}
\item \textbf{The threshold.} At $p=3/2$ the conjecture fails for $s=3.98<\sec^2\frac{\pi}{3}=4$, as \eqref{eq:two} fails at an explicit point
  (Corollary~\ref{cor:false}). In fact $3.9572\le s_0(3/2)<3.9575$, and we obtain certified bounds of similar
  accuracy at five other values of $p$ (Proposition~\ref{prop:bracket}). The part of the open window where the conjecture fails is
  under $1\%$ of its length at $p=7/5$ and about $31\%$ at $p=19/10$. In the other direction, for all $p\in(4/3,1.99]$
  we prove, with computer assistance, that the conjectured constant is correct for all $s$ up to an explicit level above
  Jaguzovi\'c's bound $p/(p-1)$ \cite[Thm.~1]{Jag2026} (Proposition~\ref{prop:cells}).
\item \textbf{An explicit counterexample.} We write down in closed form a function $f$, built from a conformal map of the unit disc
  onto the plane minus three radial slits, and certify that it violates \eqref{eq:HV} at $(p,s)=(3/2,3.98)$ (Proposition~\ref{prop:explicit}). The construction is delicate and needs a boundary arc of length $\delta=\exp(-2500)$. The earlier failures \cite[Sec.~8]{Mel2023},
  \cite[Sec.~1]{Jag2026} are failures of the pointwise inequality \eqref{eq:two}, not of \eqref{eq:HV} for a function $f$.
\item \textbf{The best constant.} For $1<p<2$ and $s\le\sec^2\frac{\pi}{2p}$, the proof of Theorem~\ref{thm:B}
  reduces $\Cst$ to a one-variable obstacle problem (Proposition~\ref{prop:truec}). A discretization, solved by linear
  programming (numerical, not certified), gives $\Cst/\CHV-1\ge1.08\cdot10^{-5}$ at $(p,s)=(3/2,3.98)$ and
  $\ge3.82\cdot10^{-5}$ at $(3/2,4)$ (Section~\ref{sec:truec}).
\end{itemize}

All the proofs cited above for $1<p<2$ use the method of plurisubharmonic minorants. Put $z=\Pp f$ and $w=\overline{\Pm f}$. Both extend analytically to the unit disc, and $w(0)=0$. With $C=\CHV$, \eqref{eq:HV} is equivalent to $\int_\T G(z,w)\,\frac{d\theta}{2\pi}\ge0$, where
$G(z,w)=A^p|z+\bar w|^p-\big(\frac{|z|^s+|w|^s}{2}\big)^{p/s}$ and $A=1/(2\cos\frac{\pi}{2p})$. The proofs show that the plurisubharmonic function $E=\tan\frac{\pi}{2p}\,\mathrm{Re}\,(zw)^{p/2}$ lies below $G$.
Since $E$ vanishes when $w=0$, the sub-mean-value property then gives $\int_\T G\ge\int_\T E\ge0$. In the variables $y=\log|z/w|$ and $t=\arg(zw)$ one has $G=|zw|^{p/2}\Gamma(y,t)$ and $E=|zw|^{p/2}e(t)$, where
\[
\Gamma(y,t)=\frac{(\cosh y+\cos t)^{p/2}}{(1+\cos\frac{\pi}{p})^{p/2}}-\cosh\Big(\frac{sy}{2}\Big)^{p/s},\qquad
e(t)=\tan\frac{\pi}{2p}\cos\frac{pt}{2}\quad(|t|\le\pi).
\]
Thus $E\le G$ becomes the pointwise inequality $\Gamma\ge e$, which is \eqref{eq:two} in Section~2. The reduction goes
back to \cite{HV2000,HV2010} (see \cite[Sec.~3]{Mel2023}), and \eqref{eq:two} appears in \cite[(20), (22), (37)]{Mel2023}
and \cite[(2)]{Jag2026}. Melentijevi\'c \cite[Sec.~8]{Mel2023} states that \eqref{eq:two} fails at $s=\sec^2\frac{\pi}{2p}$ for
$p>4/3$, and Jaguzovi\'c \cite[Sec.~1]{Jag2026} gives an explicit point $(y,t)$ at which it fails for $(p,s)=(3/2,4)$. Both note that this method cannot reach $s=\sec^2\frac{\pi}{2p}$, and the
conjecture was still expected to hold in the open window \cite[Sec.~1]{Jag2026}.

\medskip\noindent\textbf{Idea of the proof.} On $\T$ the product $g=zw$ and the ratio $|z/w|$ can be prescribed
independently (Lemma~\ref{lem:lift}). Choosing $|z/w|$ so as to minimize $\Gamma$ pointwise, and putting
$m(t)=\inf_y\Gamma(y,t)$, we reduce \eqref{eq:HV} to the inequality $\int_\T|g|^{p/2}m(\arg g)\ge0$ for analytic $g$ with
$g(0)=0$. By Cole's theorem \cite[Thm.~2.1]{HKV2003} and homogeneity, this holds if and only if $|\zeta|^{p/2}m(\arg\zeta)$
has a subharmonic minorant on $\C$ of the form $|\zeta|^{p/2}\varphi(\arg\zeta)$. Now $\Gamma=e=0$ at the \emph{contact
points} $(y,t)=(0,\pm\pi/p)$, and $m\le e+O((t\mp\pi/p)^2)$ near $t=\pm\pi/p$ (Lemma~\ref{lem:contact}). Since
$\varphi''+\frac{p^2}{4}\varphi\ge0$ and $[-\pi/p,\pi/p]$ is exactly a half-period of $\cos\frac{pt}{2}$, it follows that
every such $\varphi$ equals $e$ on $|t|\le\pi/p$ and lies above $e$ elsewhere (Lemma~\ref{lem:forcing}). As $\varphi\le m$,
a minorant can exist only if $m\ge e$, which is \eqref{eq:two}. Thus \eqref{eq:two} is necessary as well as sufficient
(Theorem~\ref{thm:B}), and a single point where it fails, for some $s\le\sec^2\frac{\pi}{2p}$, yields a function $f$ that
violates \eqref{eq:HV} at that $s$ (Proposition~\ref{prop:fail}).

Near $s=\sec^2\frac{\pi}{2p}$ such a
point exists for every $p\in(4/3,2)$, because there the contact point $(0,\pi/p)$ becomes a degenerate saddle point of
$\Gamma-e$ (Proposition~\ref{prop:saddle}): along a curve through it, $\Gamma-e$ has a negative quartic term, and this
term changes sign at $p=4/3$, the right end point of Melentijevi\'c's range $1<p\le4/3$ (Remark~\ref{rem:H}).
By continuity in $s$, a strict failure at $s=\sec^2\frac{\pi}{2p}$ persists for slightly smaller $s$, inside the
conjectured range. In this way Jaguzovi\'c's point \cite[Sec.~1]{Jag2026}, found at $s=4$, already refutes the conjecture
at $p=3/2$ (Section~5).

The one-variable part of this argument is due to Hollenbeck, Kalton and Verbitsky \cite[Remarks after Thm.~2.1, and
proofs of Thms.~5.3, 5.5 and Prop.~5.4]{HKV2003}, who use Cole's theorem to obtain a necessary condition on a ray where
the function to be minorized vanishes, and disprove an inequality by showing that this condition fails. In two
variables they give the plurisubharmonic criterion \cite[Thm.~2.3]{HKV2003}. The new ingredient is the reduction of the
two-variable problem to one variable (Lemma~\ref{lem:lift}), which yields Proposition~\ref{prop:fail} and makes their
criterion explicit.

No computer is used in the proof of Theorem~\ref{thm:B}. The proof of Theorem~\ref{thm:A} needs one only for the sign
of the function $H$ of Proposition~\ref{prop:saddle}, and even this sign is immediate at $p=3/2$, where $H=1$. This sign is
certified by interval arithmetic in Arb \cite{Arb}, and so are Propositions~\ref{prop:point}, \ref{prop:explicit},
\ref{prop:bracket}, \ref{prop:cells} and~\ref{prop:falsecells} and the values at Jaguzovi\'c's point in Section~5. For the sign of
$H$ and Propositions~\ref{prop:point}, \ref{prop:explicit} and~\ref{prop:bracket} we also certified the results with
independently written programs, in mpmath \cite{mpmath} or in Arb. The Remark after Proposition~\ref{prop:explicit} and the
linear programming computations of Section~\ref{sec:truec} are numerical and not certified. The programs and their logs
are in the repository cited on the first page.

Theorem~\ref{thm:B} is proved in Sections~2--4 and Theorem~\ref{thm:A} in Section~5, where we also treat $p=3/2$
in closed form. In Section~\ref{sec:bracket} we bracket $s_0(p)$, in Section~\ref{sec:truec} we study the best constant, and in Section~\ref{sec:discussion} we discuss open problems suggested by our results.

\section{Set-up}

Fix $1<p<2$ and $s>0$, put $q=p/2$ and $\vartheta=\pi/(2p)$, so that $A=1/(2\cos\vartheta)$ and $\CHV=2^{1/s}A$, and let $G$, $E$,
$\Gamma$ and $e$ be as in Section~1. Integrals over $\T$ written without a measure are taken with respect to $\frac{d\theta}{2\pi}$. For a trigonometric polynomial $f$ the functions $z=\Pp f$ and $w=\overline{\Pm f}$ extend to polynomials in the disc with
$w(0)=0$ and $f=z+\bar w$ on $\T$, and \eqref{eq:HV} with $C=\CHV$ is equivalent, after raising both sides to the power $p$ and dividing by $2^{p/s}$, to
$\int_\T G(z,w)\,\frac{d\theta}{2\pi}\ge0$. Conversely, every pair of polynomials $(z,w)$ with $w(0)=0$ arises from
$f=z+\bar w$. Thus, by density and M.~Riesz's theorem, \eqref{eq:HV} holds with $C=\CHV$ if and only if
\begin{equation}\label{eq:discs}
\int_\T G(z,w)\,\frac{d\theta}{2\pi}\ge0\quad\text{for every pair of polynomials } (z,w)\text{ with } w(0)=0.
\end{equation}

On $\{zw\ne0\}$, with $y=\log(|z|/|w|)$ and $t=\arg(zw)$, we have $|z+\bar w|^2=2|zw|(\cosh y+\cos t)$, and hence,
as $2A^2=1/(1+\cos\frac{\pi}{p})$, $G(z,w)=|zw|^{q}\,\Gamma(y,t)$. Also $E(z,w)=\tan\vartheta\,\mathrm{Re}\,(zw)^q=|zw|^qe(t)$
(principal branch), where $e$ is extended $2\pi$-periodically. This $E$ is the plurisubharmonic minorant used in
\cite{Jag2026,Kalaj2019,Mel2023} and \cite[Lemma~4.1]{MM2022}, and, up to a constant factor, in \cite{HV2000}. As a function of $\zeta=zw$
it is harmonic off the half-line $(-\infty,0]$, near each point of $(-\infty,0)$ it is the maximum of two harmonic functions, and its
mean over $|\zeta|=r$ is $r^q\tan\vartheta\,\sin(q\pi)/(q\pi)>0=E(0)$. It is therefore subharmonic in $\zeta$
\cite[Ch.~I, (4.12), (4.16)]{Dem}, and hence plurisubharmonic in $(z,w)$ \cite[Ch.~I, (5.11)]{Dem}.

Let $m(t)=\inf_{y\in\R}\Gamma(y,t)$. The pointwise inequality, called ``elementary'' in \cite{Mel2023,Jag2026}, is
\begin{equation}\label{eq:two}
\Gamma(y,t)\ge e(t)\qquad\text{for all } y\in\R,\ t\in[-\pi,\pi],\qquad\text{i.e. } m\ge e .
\end{equation}
With $r=\exp(-|y|)$ we have $\Gamma(y,t)-e(t)=\exp(q|y|)\,\Phi(r,t)$, where
\[
\Phi(r,t)=\Big(\frac{1+r^2+2r\cos t}{2(1+\cos2\vartheta)}\Big)^q-\Big(\frac{1+r^s}{2}\Big)^{p/s}-r^qe(t)
\]
is the function of the proof of \cite[Lemma~4.1]{MM2022} and of \cite[(2)]{Jag2026}, the left-hand side of \cite[(20)]{Mel2023}. A point $(y,t)$ with $\Gamma(y,t)<e(t)$ is a \emph{failure point} of \eqref{eq:two}.

Since $\cosh(sy/2)^{1/s}$ is a power mean of $\exp(\pm y/2)$, $\Gamma$ decreases in $s$, and it is continuous in $s$. Hence
the $s>0$ for which \eqref{eq:two} holds form an interval $(0,s_0(p)]$. It is not empty: \eqref{eq:two} holds at
$s=p/(p-1)$ for $4/3<p<2$ \cite[Thm.~1 and its proof in Sec.~2]{Jag2026} and at $s=\sec^2\vartheta$ for $1<p\le4/3$
\cite[Sec.~8]{Mel2023}. Moreover $s_0(p)\le\sec^2\vartheta$: as $q\pi/p=\pi/2$ and $1+\cos\frac{\pi}{p}=2/\sec^2\vartheta$, we have $e(\pi/p)=0$ and, for every $1<p<2$ and $s>0$,
\[
\Gamma(y,\pi/p)-e(\pi/p)=\Big(1+\frac{\sec^2\vartheta}{2}(\cosh y-1)\Big)^{q}-\cosh(sy/2)^{p/s}=\frac p8(\sec^2\vartheta-s)y^2+O(y^4),
\]
which is negative for small $y\ne0$ when $s>\sec^2\vartheta$. This expansion also explains the end point of the
conjectured range. By \cite[Sec.~2]{MM2022},
$\Cst\ge2^{1/s}\cosh(sy/2)^{1/s}\,(2\cosh y+2\cos(\pi/p))^{-1/2}$ for every $y\ge0$. The right-hand side equals $\CHV$ at
$y=0$ and, as one sees by raising both sides to the power $p$, exceeds it exactly when $\Gamma(y,\pi/p)<0$. Hence
$\Cst>\CHV$ for $s>\sec^2\vartheta$. If, on the other hand,
$s\le\sec^2\vartheta$, then $\Gamma(y,t)\to+\infty$ as $|y|\to\infty$, uniformly in~$t$,\footnote{Since $\cosh y+\cos t\ge\cosh y-1$, we have
$\Gamma(y,t)\ge\big((2\cos\vartheta)^{-p}-2^{-p/s}\big)\exp(q|y|)+o(\exp(q|y|))$ uniformly in $t$, and the bracket is positive if and only if
$x:=2\cos\vartheta<2^{1/s}$. This is clear if $x\le1$. If $x>1$ (note $x<\sqrt2$, as $\vartheta>\pi/4$), it follows from
$s\le4/x^2<1/\log_2x$, as $x^2-4\log_2x$ decreases on $[1,\sqrt2]$ to $0$.} so $m(t)$ is attained and all minimizers lie in a bounded set.

\begin{lemma}[contact points]\label{lem:contact}
The function $\psi(t):=\Gamma(0,t)-e(t)$ satisfies $\psi(\pm\pi/p)=\psi'(\pm\pi/p)=0$, for every $s$. Hence $m(\pm\pi/p)\le0$ and
$m\le e+C_0(t\mp\pi/p)^2$ near $\pm\pi/p$, for some constant $C_0$.
\end{lemma}
\begin{proof}
At $(0,\pm\pi/p)$ both terms of $\Gamma$ equal $1$, so $\Gamma(0,\pm\pi/p)=0=e(\pm\pi/p)$. Since $\sin2\vartheta/(1+\cos2\vartheta)=\tan\vartheta$, we have
$\psi'(\pi/p)=-q\sin2\vartheta/(1+\cos2\vartheta)+q\tan\vartheta=0$. By symmetry the same holds at $-\pi/p$, and the
rest follows from $m\le\Gamma(0,\cdot)=e+\psi$, as $\psi$ is smooth near $\pm\pi/p$.
\end{proof}

\section{Subtrigonometric functions and a lifting lemma}

In this section we prove the two lemmas on which Proposition~\ref{prop:fail} rests.

A $2\pi$-periodic $\varphi:\R\to\R$ is \emph{$q$-subtrigonometric} if $|\zeta|^q\varphi(\arg\zeta)$, with value $0$ at $\zeta=0$, is
subharmonic on $\C$.
Formally, $\Delta(r^q\varphi(t))=r^{q-2}(\varphi''+q^2\varphi)$ in polar coordinates $\zeta=re^{it}$. To make this precise, note that $\varphi$ is integrable on $\T$,
because a subharmonic function that is not $\equiv-\infty$ is locally integrable. Let $0\le a\in C_c^\infty(0,\infty)$ and
$0\le b\in C^\infty(\T)$. Since $\Delta(|\zeta|^q\varphi(\arg\zeta))\ge0$ as a distribution,
$\iint r^q\varphi(t)\,\Delta\big(a(r)b(t)\big)\,r\,dr\,dt\ge0$, and two integrations by parts in $r$ turn this into
$\int r^{q-1}a\,dr\int\varphi\,(b''+q^2b)\,dt\ge0$. Thus $\mu:=\varphi''+q^2\varphi$ is a nonnegative measure, $\varphi''=\mu-q^2\varphi$ is a measure, and $\varphi'$ has
bounded variation. Since a subharmonic function is the limit of
its averages over small discs, $\varphi$ equals its continuous representative, which has finite one-sided derivatives everywhere.
By \cite[Prop.~3.3]{HKV2003}, $x\mapsto\varphi(x/q)$ is then trigonometrically convex, that is, $\varphi$ is
$q$-trigonometrically convex in the sense of Levin \cite{Levin}.

\begin{lemma}[rigidity; compare {\cite[Lemma~3.1, Prop.~3.4 and proof of Thm.~5.5]{HKV2003}}]\label{lem:forcing}
If $\varphi$ is $q$-subtrigonometric and $\varphi\le m$, then $\varphi=e$ on $I:=[-\pi/p,\pi/p]$ and $\varphi\ge e$ on the whole circle. In
particular, if such a $\varphi$ exists, then $e\le m$ everywhere.
\end{lemma}
\begin{proof}
\emph{Step 1: $\varphi=\beta\cos(qt)$ on $I$.} The interval $I$ is a half-period of $c(t)=\cos(qt)$: $c''+q^2c=0$, $c>0$ inside $I$, $c(\pm\pi/p)=0$ and $c'(\pm\pi/p)=\mp q$. Integrating $c\,d\mu$ over
$\mathrm{int}\,I$ by parts (the boundary terms $c\varphi'$ vanish, as $c(\pm\pi/p)=0$ and $\varphi$ has finite one-sided
derivatives) gives
$0\le\int_{\mathrm{int}\,I}c\,d\mu=q\big(\varphi(\pi/p)+\varphi(-\pi/p)\big)\le q\big(m(\pi/p)+m(-\pi/p)\big)\le0$ by
Lemma~\ref{lem:contact}. Consequently $\varphi(\pm\pi/p)=0$ and $\mu=0$ inside $I$, so that $\varphi=\beta\cos(qt)$ on $I$ for some $\beta\in\R$.

\emph{Step 2: $\varphi\ge\beta\cos(qt)$ on $[-\pi,\pi]$.} Put $\rho=\varphi-\beta\cos(qt)$ and let $\pi/p<t\le\pi$.
By Step~1, $\rho(\pi/p)=\rho'_-(\pi/p)=0$. Since $\rho''+q^2\rho=\mu\ge0$, we have $\rho'_+(\pi/p)\ge\rho'_-(\pi/p)=0$,
and integrating by parts as in Step~1 gives
$q\rho(t)=\sin q(t-\pi/p)\,\rho'_+(\pi/p)+\int_{(\pi/p,t]}\sin q(t-\sigma)\,d\mu(\sigma)$.
Both terms are nonnegative, because $0\le q(t-\sigma)<\pi$ for $\pi/p\le\sigma\le t$, and hence $\rho(t)\ge0$.
In the same way $\rho\ge0$ on $[-\pi,-\pi/p]$.

\emph{Step 3: $\beta=\tan\vartheta$.} By Steps~1 and~2 and Lemma~\ref{lem:contact},
$(\beta-\tan\vartheta)\cos(qt)\le\varphi-e\le m-e\le C_0(t-\pi/p)^2$ for all $t$ near $\pi/p$. As $\cos(qt)$
changes sign at $\pi/p$, with derivative $-q\ne0$, this forces $\beta=\tan\vartheta$. Hence $\varphi=e$ on $I$, and
$\varphi\ge e$ on $[-\pi,\pi]$ by Step~2.
\end{proof}

\begin{lemma}[lifting lemma]\label{lem:lift}
Let $g\not\equiv0$ be a polynomial in the disc variable $\xi$ with $g(0)=0$, and write $g=\xi^kBg_0$ with $k\ge1$, $B$ the
Blaschke product of the zeros of $g$ in $0<|\xi|<1$, and $g_0$ zero-free in the open disc. Let $y$ be a real trigonometric polynomial, let $Y$ be the
polynomial with $\mathrm{Re}\,Y=y$ on $\T$ and $\mathrm{Im}\,Y(0)=0$, and put $z=Bg_0^{1/2}e^{Y/2}$,
$w=\xi^kg_0^{1/2}e^{-Y/2}$. Then $z$ and $w$ are analytic in the disc and continuous on its closure, $w(0)=0$, $zw=g$, and
$G(z,w)=|g|^q\,\Gamma(y,\arg g)$ on $\T$ outside the finitely many zeros of $g$. At those zeros $z=w=0$ and $G(z,w)=0$.
\end{lemma}
\begin{proof}
Up to a constant factor, $g_0$ is a product of factors $1-\xi/b$ with $|b|\ge1$, each with positive real part in the
open disc. Their principal square roots are analytic in the open disc and continuous on its closure, and their product
is a square root $g_0^{1/2}$ of $g_0$, which vanishes at the zeros of $g_0$ on $\T$. Also $e^{\pm Y/2}$ is bounded. On
$\T$ we have $|B|=1$, so $|z/w|=e^{y}$ there, and as $zw=g$ the formula for $G(z,w)$ follows from the identity
$G(z,w)=|zw|^q\Gamma(\log|z/w|,\arg zw)$ of Section~2.
\end{proof}

\section{From a pointwise failure to a counterexample}

\begin{proposition}\label{prop:fail}
Let $s\le\sec^2\vartheta$. If $\Gamma(y^*,t^*)<e(t^*)$ for some $(y^*,t^*)\in\R^2$, then \eqref{eq:HV} fails at $(p,s)$ with
$C=\CHV$.
\end{proposition}
\begin{proof}
Since $m(t^*)\le\Gamma(y^*,t^*)<e(t^*)$, Lemma~\ref{lem:forcing} shows that no $q$-subtrigonometric $\varphi\le m$
exists. We show that this forces \eqref{eq:HV} to fail: by Cole's theorem and homogeneity some polynomial $g$ with $g(0)=0$ has
$\int_\T|g|^qm(\arg g)<0$, and Lemma~\ref{lem:lift}, applied with a smoothed minimizer $y$, lifts $g$ to a pair $(z,w)$
with $\int_\T G(z,w)<0$.

Let $M(\zeta)=|\zeta|^qm(\arg\zeta)$ and $M(0)=0$. Since $m(t)=\min_{|y|\le R}\Gamma(y,t)$ for some $R$ independent
of $t$ (Section~2, as $s\le\sec^2\vartheta$), $M$ is continuous on $\C$. Cole's theorem (sketched in
\cite{Gam} and proved in \cite[Thm.~2.1]{HKV2003}), applied to polynomials vanishing at $0$, states: \emph{for an upper semicontinuous $F:\C\to[-\infty,\infty)$, $\int_\T F\circ g\,\frac{d\theta}{2\pi}\ge0$ for every
polynomial $g$ with $g(0)=0$ if and only if some subharmonic $v\le F$ has $v(0)\ge0$.} Hence, if $\int_\T M\circ g\ge0$ for every
such $g$, then the largest subharmonic minorant $V$ of $M$ (the upper semicontinuous regularization of the supremum of all
subharmonic minorants of $M$ \cite[Ch.~I, (4.24)]{Dem}, which is $\le M$ as $M$ is continuous) has $V(0)\ge0$.
Since $M(r\zeta)=r^qM(\zeta)$ for $r>0$, the function $r^{-q}V(r\,\cdot)$ is again a subharmonic minorant of $M$, so that
$r^{-q}V(r\zeta)\le V(\zeta)$ for every $r>0$. Applying this with $r$ and with $1/r$, we see that $V$ is $q$-homogeneous.
Moreover, $V$ is finite off $0$: if $V(\zeta_0)=-\infty$ for some $\zeta_0\ne0$, then $V=-\infty$ on the ray through
$\zeta_0$, which is not polar, so that $V\equiv-\infty$, contrary to $V(0)\ge0$. As $0\le V(0)\le M(0)=0$, $V=|\zeta|^q\varphi(\arg\zeta)$ for the $q$-subtrigonometric function
$\varphi:=V(e^{i\,\cdot})\le m$, which cannot exist. Therefore some polynomial $g$ with $g(0)=0$ satisfies
$\int_\T|g|^qm(\arg g)<0$, and $g\not\equiv0$ because $M(0)=0$.

Let $y_{\min}(t)$ be the smallest minimizer of
$\Gamma(\cdot,t)$. By Section~2 it is bounded. It is also lower semicontinuous, so that
$\theta\mapsto y_{\min}(\arg g(e^{i\theta}))$ is measurable. Indeed, if $t_n\to t$ and $y_{\min}(t_n)\to\hat y$, then
$\Gamma(\hat y,t)=\lim m(t_n)=m(t)$ by joint continuity of $\Gamma$ and continuity of $m$, so $\hat y$ is a minimizer
and $\hat y\ge y_{\min}(t)$. Let $y_n$ be the $n$th Fej\'er mean of $\theta\mapsto y_{\min}(\arg g(e^{i\theta}))$. The $y_n$ are real
trigonometric polynomials, uniformly bounded and converging almost everywhere. By dominated convergence
$\int_\T|g|^q\Gamma(y_n,\arg g)\to\int_\T|g|^qm(\arg g)<0$. We fix $n$ with a negative integral and take $z,w$ from
Lemma~\ref{lem:lift} with $y=y_n$. Then $f=z+\bar w\in C(\T)$, $\Pp f=z$ and $\Pm f=\bar w$ (as $w(0)=0$), and
$\int_\T G(z,w)\frac{d\theta}{2\pi}<0$, so $f$ violates \eqref{eq:HV}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
If \eqref{eq:two} holds, then $E\le G$ on $\{zw\ne0\}$, hence everywhere by continuity. For every pair $(z,w)$ in
\eqref{eq:discs} the sub-mean-value property of the plurisubharmonic function $E$ then gives
$\int_\T G(z,w)\ge\int_\T E(z,w)\ge E(z(0),0)=0$, so \eqref{eq:HV} holds with $C=\CHV$. If \eqref{eq:two} fails, then Proposition~\ref{prop:fail} gives a function $f$ that violates \eqref{eq:HV}
with $C=\CHV$. Finally, \eqref{eq:two} holds exactly for $s\in(0,s_0(p)]$ (Section~2).
\end{proof}

\section{The conjecture fails near \texorpdfstring{$s=\sec^2(\pi/(2p))$}{s = sec\^{}2(pi/(2p))}}

By Proposition~\ref{prop:fail} it suffices to find one failure point of \eqref{eq:two}.

\begin{proposition}[a degenerate saddle at $s=\sec^2\vartheta$]\label{prop:saddle}
Let $p\in(4/3,2)$ and $s=S:=\sec^2\vartheta$, and put $u=S-1$, $K=(p-1)u-1$ and
\[
H=-2(p-1)u^2+\big(3(2-p)^2+2p\big)u+3(2-p)^2-2 .
\]
Then $K>0$ and $H>0$ (the sign of $H$ is certified by interval arithmetic). Along the curve
$t=\pi/p-\frac{a_{21}}{2a_{02}}y^2$, where $a_{02}=pK/8$ and $a_{21}=p(2-p)\tan\vartheta\,S/16>0$,
\[
\Gamma-e=Q_4(p)\,y^4+O(y^6),\qquad Q_4(p)=-\frac{pSuH}{384K}<0,
\]
so $\Gamma<e$ on this curve for small $y\ne0$. At $p=3/2$ one has $u=3$, $K=\frac12$, $H=1$ and $Q_4=-\frac3{32}$. Moreover,
$H$, as a function of $p\in(1,2)$, vanishes at $p=4/3$.
\end{proposition}
\begin{proof}
Write $\Psi=\Gamma-e$ and $\tau=t-\pi/p$. As the $y^2$-term of $\Psi$ vanishes at $s=S$ (Section~2), we
expand to weight $4$ ($y$ of weight $1$, $\tau$ of weight $2$) and complete the square in $\tau$. Near $(0,\pi/p)$ we have $\cosh y+\cos t>0$, so $\Psi$ is real-analytic there. It is even in $y$, so $\partial_y\Psi=0$ at $(0,\pi/p)$, and $\Psi=\partial_t\Psi=0$ there by Lemma~\ref{lem:contact}. Hence
\begin{equation}\label{eq:taylor}
\Psi(y,\pi/p+\tau)=a_{20}y^2+a_{02}\tau^2+a_{21}y^2\tau+a_{40}y^4+O\big(|\tau|^3+y^2\tau^2+y^4|\tau|+y^6\big).
\end{equation}
Put $D=1+\cos2\vartheta=2\cos^2\vartheta=2/S$, $X=\cosh y-1=\tfrac{y^2}{2}+\tfrac{y^4}{24}+O(y^6)$ and
$\chi(\tau)=1+\cos(\pi/p+\tau)$, so that $\chi(0)=D$, $\tan^2\vartheta=S-1=u$ and $\Gamma=\big((\chi(\tau)+X)/D\big)^q-\cosh(sy/2)^{p/s}$.

At $\tau=0$, from $\log\cosh v=\tfrac{v^2}{2}-\tfrac{v^4}{12}+O(v^6)$ we get
\[
\cosh(sy/2)^{p/s}=1+\frac{ps}{8}\,y^2+\Big(\frac{p^2s^2}{128}-\frac{ps^3}{192}\Big)y^4+O(y^6),
\]
while
$(1+X/D)^q=1+qX/D+\tfrac{q(q-1)}{2}X^2/D^2+O(X^3)$ has $y^2$-coefficient $\tfrac{pS}{8}$ and $y^4$-coefficient
$\tfrac{pS}{96}+\tfrac{p(p-2)S^2}{128}$. This gives $a_{20}=\tfrac p8(S-s)$, which vanishes at $s=S$, and then
\[
a_{40}=\tfrac{pS^3}{192}-\tfrac{p^2S^2}{128}+\tfrac{pS}{96}+\tfrac{p(p-2)S^2}{128}=\tfrac{pS(S-1)(S-2)}{192}.
\]
Next, the $y^2$-coefficient of $((\chi(\tau)+X)/D)^q$ is $\tfrac{q}{2D}(\chi(\tau)/D)^{q-1}$. Since $\chi'(0)/D=-\tan\vartheta$ (as $\sin2\vartheta/(2\cos^2\vartheta)=\tan\vartheta$), we get
$a_{21}=\tfrac{q(1-q)}{2D}\tan\vartheta=\tfrac{p(2-p)}{16}\tan\vartheta\,S$.

At $y=0$ we use $\chi(\tau)/D=1-\tan\vartheta\,\tau-\tfrac12(1-\tfrac S2)\tau^2+O(\tau^3)$ and
$-e(\pi/p+\tau)=\tan\vartheta\sin(q\tau)=q\tan\vartheta\,\tau+O(\tau^3)$. The linear terms cancel, and
$a_{02}=-\tfrac q2(1-\tfrac S2)+\tfrac{q(q-1)}{2}u=\tfrac q4\big((2q-1)u-1\big)=\tfrac p8K$.

Here $K>0$: with $x=\frac\pi2-\frac{\pi}{2p}\in(0,\frac\pi4)$ we have $p-1=\frac{2x}{\pi-2x}$ and $u=\cot^2x$, so
$K>0$ if and only if $\sin^2x<\frac{2x}{\pi}$, and $\frac{2x}{\pi}-\sin^2x$ vanishes at $x=0$ and $x=\frac\pi4$ and is strictly concave
(its second derivative~$-2\cos2x$ is negative), hence positive in between. Thus $a_{02}>0$. On the parabola $\tau=-\tfrac{a_{21}}{2a_{02}}y^2$,
where $a_{02}\tau^2+a_{21}y^2\tau$ is smallest for fixed $y$, every remainder term in \eqref{eq:taylor} is $O(y^6)$ (each has weight at least $6$), so
$\Psi=Q_4y^4+O(y^6)$ with
\[
Q_4=a_{40}-\frac{a_{21}^2}{4a_{02}}=\frac{pSu\,\big(2K(S-2)-3(2-p)^2S\big)}{384K}=-\frac{pSu\,H}{384K},
\]
using $a_{21}^2=p^2(2-p)^2uS^2/256$ and, with $S=u+1$, $2K(S-2)-3(2-p)^2S=-H$.

It remains to show that $H>0$ on $(4/3,2)$. Regard $H=H(p,u)$ as a polynomial and put $u=u(p)=\tan^2\frac{\pi}{2p}$. We compute
$\frac{d}{dp}H$ and $\frac{d^2}{dp^2}H$ by the chain rule, with $u'(p)=-\frac{\pi}{p^2}\sqrt u\,(1+u)$ and
$u''(p)=\frac{2\pi}{p^3}\sqrt u\,(1+u)+\frac{\pi^2}{2p^4}(1+u)(1+3u)$.
(i) $u(4/3)=\tan^2\frac{3\pi}{8}=(1+\sqrt2)^2=3+2\sqrt2$ is a root of $u^2-6u+1$, and $H(4/3,u)=-\tfrac23(u^2-6u+1)$; so
$H=0$ at $p=4/3$.
(ii) $u(2)=1$, $H(2,1)=0$, and both partial derivatives $\partial_pH=-2u^2+(6p-10)u-6(2-p)$ and
$\partial_uH=-4(p-1)u+3(2-p)^2+2p$ vanish at $(2,1)$. With $u'(2)=-\pi/2$ this gives $\frac{d}{dp}H(2)=0$ and
$\frac{d^2}{dp^2}H(2)=\partial_p^2H+2\partial_p\partial_uH\,u'+\partial_u^2H\,u'^2=12+2\pi-\pi^2>0$, since at $(2,1)$ we have $\partial_p^2H=6u+6=12$, $\partial_p\partial_uH=-4u+6p-10=-2$ and
$\partial_u^2H=-4(p-1)=-4$ (the term $\partial_uH\,u''$ vanishes). Evaluating
$H$ and these derivatives in interval arithmetic (Arb \cite{Arb}, 100 bits) on
intervals with rational end points, bisected until the sign is decided, we obtain
$\frac{d}{dp}H>0$ on $[\frac43,\frac{403}{300}]$, $H>0$ on $[\frac{403}{300},\frac{199}{100}]$ and
$\frac{d^2}{dp^2}H>0$ on $[\frac{199}{100},2]$. By (i), (ii), the mean value theorem and Taylor's formula with Lagrange
remainder, $H>0$ on $(4/3,2)$.
\end{proof}

\begin{remark}\label{rem:H}
By the proof above, $H=0$ and $\frac{d}{dp}H>0$ at $p=4/3$, so $H<0$ on an interval $(4/3-\varepsilon,4/3)$.
Thus $H$ changes sign at $p=4/3$, where Melentijevi\'c's range $1<p\le4/3$ ends, and Proposition~\ref{prop:saddle} proves
his observation \cite[Sec.~8]{Mel2023} that \eqref{eq:two} fails at $s=\sec^2\vartheta$ for $p>4/3$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Proposition~\ref{prop:saddle}, at $s=\sec^2\vartheta$ there is a point $(y^*,t^*)$ with $\Gamma(y^*,t^*)<e(t^*)$. By continuity
in $s$ the strict inequality persists for $s\in[s_1,\sec^2\vartheta]$ with some $s_1<\sec^2\vartheta$, and Proposition~\ref{prop:fail} gives the theorem.
\end{proof}

The failure can be made explicit at $p=3/2$. Jaguzovi\'c's point $(y,t)=(\log2,\pi/2)$ \cite[Sec.~1]{Jag2026} (his
$r=1/2$) has $\Gamma-e=-1.3102\cdot10^{-3}$ for $s=4$ and $\Gamma-e<0$ for every $s>3.9777$ (certified with Arb), so by
Proposition~\ref{prop:fail} it gives counterexamples strictly inside the conjectured range. For $s=3.98$, the value used
in Proposition~\ref{prop:explicit} below, it gives only $\Gamma-e=-1.398\cdot10^{-4}$, also certified. The point of the
next proposition, on the same line $t=\pi/2$, gives a value about three times as large in absolute value.
\begin{proposition}\label{prop:point}
For $p=3/2$, $s=3.98$, $y=\log\frac95$ and $t=\frac\pi2$,
\begin{gather*}
\Gamma(y,t)-e(t)=\Big(\frac{106}{45}\Big)^{3/4}-X_0^{75/199}-\frac{\sqrt3\,\sqrt{2-\sqrt2}}{2},\qquad
X_0=\frac{(9/5)^{199/100}+(5/9)^{199/100}}{2},\\
\Gamma(y,t)-e(t)\in-4.17314647396549\cdot10^{-4}+[-10^{-18},10^{-18}].
\end{gather*}
\end{proposition}
\begin{proof}
Here $\cosh y=\frac12(\frac95+\frac59)=\frac{53}{45}$, $\cos t=0$ and $1+\cos2\vartheta=1+\cos\frac{2\pi}{3}=\frac12$, so
the first term of $\Gamma$ is $(\frac{106}{45})^{3/4}$. As $\frac s2=\frac{199}{100}$ and $\frac ps=\frac{75}{199}$, the second
term is $X_0^{75/199}$, and $e(\frac\pi2)=\tan\frac\pi3\cos\frac{3\pi}{8}=\frac{\sqrt3\,\sqrt{2-\sqrt2}}{2}$. We compute the
enclosure in Arb at 200 bits.
\end{proof}

Propositions~\ref{prop:fail} and~\ref{prop:point} already show that \eqref{eq:HV} fails with
$C=\CHV$ at $(p,s)=(3/2,3.98)$ (Corollary~\ref{cor:false} below). That argument rests on Cole's theorem and is not
constructive. We now give a counterexample in closed form. We look for $g=zw$ with $\arg g$ constant on each of three arcs of $\T$. On a short arc of
length $\delta$ the pair $(\log|z/w|,\arg zw)$ is a failure point $(y_2,t_2)$ of \eqref{eq:two}. On the two long arcs
$|z|=|w|$, and $\arg zw$ is either $-\pi/p=-\frac{2\pi}{3}$, so that the pair is the contact point $(0,-\pi/p)$, where
$\Gamma=e=0$, or an angle $t_3$ slightly
larger than $\pi/p$. Such a $g$ maps the disc conformally onto $\C$ minus three radial slits. Heuristically, the weight $|zw|^q$ has a power singularity at each end point of an arc, with exponent $q/\pi$ times
the jump of $\arg g$ there. At the two end points of the short arc the jumps add up to $t_3+\pi/p>2\pi/p$, so the
exponents add up to more than $2q/p=1$, and the integral is dominated by the part near the short arc as $\delta\to0$. The leading term of that part would vanish if $\Gamma$ were replaced by $e$, so its sign is decided by $\Gamma-e$, which is negative on the short arc and small and
positive just past $t=\pi/p$ (see the Remark after Proposition~\ref{prop:explicit}).

\begin{proposition}[an explicit counterexample]\label{prop:explicit}
Let $p=\frac32$ and, as exact decimals, $s=3.98$, $t_2=1.79$, $t_3=\frac{2\pi}{3}+0.0136$, $y_2=0.4865$; let
$\delta=\exp(-2500)$, $\alpha_-=\frac{t_2}{\pi}+\frac23$, $\alpha_+=\frac{t_3-t_2}{\pi}$, $\alpha_\pi=2-\alpha_--\alpha_+$,
$\gamma=t_3-\frac\pi2(\alpha_-+\alpha_+)-\frac\delta4(\alpha_+-\alpha_-)$, and, with principal branches,
\[
\Pi(\xi)=\frac{(1+\xi)^{-\alpha_\pi/2}}{(1-\xi e^{i\delta/2})^{\alpha_-/2}(1-\xi e^{-i\delta/2})^{\alpha_+/2}},\qquad
Y(\xi)=y_2\Big[\frac{\delta}{2\pi}+\frac{1}{\pi i}\log\frac{1-\xi e^{-i\delta/2}}{1-\xi e^{i\delta/2}}\Big].
\]
Let $z=e^{i\gamma/2}\,\Pi\,e^{Y/2}$, $w=\xi e^{i\gamma/2}\,\Pi\,e^{-Y/2}$ and $f=z+\bar w$ on $\T$. Then $z$ and $w$ lie in
the Hardy space $H^p$, $w(0)=0$, and
\[
\int_\T G(z,w)\,\frac{d\theta}{2\pi}\in-1.391990813+[-2.6\cdot10^{-10},\,2.6\cdot10^{-10}],
\]
so $f$ violates \eqref{eq:HV} with $C=\CHV$ at $(p,s)$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
Put $g=zw=e^{i\gamma}\xi\Pi^2$, and let $\xi_k=e^{-i\delta/2},e^{i\delta/2},-1$ be the singular points of $\Pi$, with
exponents $\alpha_k=\alpha_-,\alpha_+,\alpha_\pi$. For $\theta$ in the arcs $(-\pi,-\frac\delta2)$, $(-\frac\delta2,\frac\delta2)$,
$(\frac\delta2,\pi)$ one has $(\log|z/w|,\arg zw)=(y_j,t_j)$ with $(y_1,t_1)=(0,-\frac{2\pi}{3})$, $(y_2,t_2)$ and
$(y_3,t_3)=(0,t_3)$. Indeed, on $\T$ we have $|z/w|=e^{\mathrm{Re}\,Y}$, and $\mathrm{Re}\,Y$ is $y_2$ times the harmonic
measure of the arc $(-\frac\delta2,\frac\delta2)$, namely
$\frac{\delta}{2\pi}+\frac1\pi\arg\frac{1-\xi e^{-i\delta/2}}{1-\xi e^{i\delta/2}}$. It follows that $0\le\mathrm{Re}\,Y\le y_2$ in the disc, with $\mathrm{Re}\,Y=y_2$ on that arc and $\mathrm{Re}\,Y=0$
on the other two. To compute $\arg g$ on $\T$, let
$\theta_k=-\frac\delta2,\frac\delta2,\pi$ be the arguments of the $\xi_k$, and for $\xi=e^{i\theta}$ let $\phi_k\in(0,2\pi)$
be $\theta-\theta_k$ modulo $2\pi$. Since $1-e^{i\phi}=2\sin\frac\phi2\,e^{i(\phi-\pi)/2}$ for $0<\phi<2\pi$, we get
$\arg g(e^{i\theta})=\gamma+\theta-\sum_k\alpha_k(\phi_k-\pi)/2$. This is constant on each arc, as $\sum_k\alpha_k=2$, and it
increases by $\pi\alpha_k$ when $\theta$ increases through $\theta_k$. On $(\frac\delta2,\pi)$ the choice of $\gamma$ gives the
value $t_3$. Hence the value is $t_3-\pi\alpha_+=t_2$ on $(-\frac\delta2,\frac\delta2)$, and $t_2-\pi\alpha_-=-\frac{2\pi}{3}$
on $(-\pi,-\frac\delta2)$.

Since the three singular points of $\Pi$ are distinct, near each of them only one factor of $\Pi$ is
unbounded. As $q\alpha_-\approx0.927$, $q\alpha_+\approx0.076$ and $q\alpha_\pi\approx0.497$ are less than $1$ (and $(1-\xi\overline{\xi_k})^{-\sigma}\in H^p$ when $\sigma p<1$) and
$0\le\mathrm{Re}\,Y\le y_2$, we have $z,w\in H^p$ for every $\delta\in(0,2\pi)$. Thus $f\in L^p(\T)$. Since $w(0)=0$, the Fourier coefficients of $z$ vanish for $n<0$ and those of $\bar w$ for
$n\ge0$, so that $\Pp f=z$, $\Pm f=\bar w$ and, as in Section~2, $f$ violates \eqref{eq:HV} with $C=\CHV$ if and only if $\int_\T G(z,w)\frac{d\theta}{2\pi}<0$.

By Section~2 and the values found above, the integral is
$\sum_j\Gamma(y_j,t_j)\int_{{\rm arc}_j}|zw|^q\frac{d\theta}{2\pi}$. On $\T$ we have $|zw|=|\Pi|^2$, so
$|zw|^q=\prod_k|2\sin\frac{\theta-\theta_k}{2}|^{-q\alpha_k}$. Each arc integral is therefore the integral of an explicit positive function with integrable power
singularities at the two end points of the arc. We split each arc at its midpoint and, on each half, write the distance to the
end point as $x=e^v$. Over $x\ge x_0$, where $x_0=\delta\exp(-1500)$ at the end points $\pm\frac\delta2$ and $x_0=\exp(-1500)$ at
$\pi$, the integral is enclosed by the rigorous numerical integration of Arb \cite{ArbInt} at 128 bits. Over $0<x<x_0$ it lies between $0$ and
$C_k\,(0.99)^{-a}x_0^{1-a}/(2\pi(1-a))$, since $2\sin\frac x2\ge0.99\,x$ there. Here $a=q\alpha_k$ is the exponent at that end
point, and $C_k$ is an Arb upper bound for the product of the other two factors on $[0,x_0]$. An independent Arb program
writes each arc integral as an exact term with Euler's beta function $\mathrm B$ (from the two end-point factors near
$\pm\frac\delta2$), plus two integrals that do not depend on $\delta$ (enclosed in Arb at 320 bits), plus remainders of order
$\delta$ with explicit bounds. Its enclosure lies inside the one above.
\end{proof}

Although the proof does not use it, $g$ is univalent, as claimed before Proposition~\ref{prop:explicit}.
With $\omega_k=\xi\,\overline{\xi_k}$ we
have $\mathrm{Re}\,(\xi g'/g)=1+\sum_k\alpha_k\,\mathrm{Re}\frac{\omega_k}{1-\omega_k}>1-\frac12\sum_k\alpha_k=0$, since
$\mathrm{Re}\frac{\omega}{1-\omega}>-\frac12$ for $|\omega|<1$ and $\sum_k\alpha_k=2$. Hence $g$ is starlike, and therefore univalent.
As $\arg g$ is constant on each of the three arcs and $|g|\to\infty$ at the three singular points, $g$ maps the disc onto
$\C$ minus three radial slits.

\begin{remark*}[the size of $\delta$]
This remark is heuristic, and its numbers are not certified. Put $a_\pm=q\alpha_\pm$, $a_\pi=q\alpha_\pi$ and
$\eta=a_-+a_+-1=q(t_3-\pi/p)/\pi=0.0102/\pi\approx0.00325$. Near $\theta=\pm\frac\delta2$ the weight $|zw|^q$ behaves like
$2^{-a_\pi}|\theta+\frac\delta2|^{-a_-}|\theta-\frac\delta2|^{-a_+}$, which suggests that, for small $\delta$,
$\int_\T G(z,w)\,\frac{d\theta}{2\pi}\approx\frac{1}{2\pi}\big(2^{-a_\pi}W_1\,\delta^{-\eta}+W_0\big)$, with $W_0\approx3.82$ independent of
$\delta$ and $W_1=\Gamma(y_2,t_2)\,\mathrm{B}(1-a_-,1-a_+)+\Gamma(0,t_3)\,\mathrm{B}(1-a_+,\eta)$. As $qt_2=\pi a_--\frac\pi2$ and
$qt_3=\frac\pi2+\pi\eta$, the reflection formula for Euler's Gamma function shows that this expression vanishes when $\Gamma$ is
replaced by $e$. Hence $W_1$ is the same expression with $\Gamma-e$ in place of $\Gamma$: its first term is negative, as
$(\Gamma-e)(y_2,t_2)\approx-7.7\cdot10^{-4}$, its second is positive, as
$(\Gamma-e)(0,t_3)\approx1.7\cdot10^{-5}$, and $W_1\approx-0.0053$. The integral is therefore negative only when
$\delta^{-\eta}$ exceeds about $10^3$, that is, when $\log(1/\delta)>2133$ approximately, and we take $\log(1/\delta)=2500$.
\end{remark*}

\begin{corollary}\label{cor:false}
For $p=3/2$, \eqref{eq:HV} with $C=\CHV$ fails for every $s\in[3.98,4]$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:point}, $\Gamma(y,t)<e(t)$ at $(y,t)=(\log\frac95,\frac\pi2)$ for $(p,s)=(3/2,3.98)$. Since
$\Gamma$ decreases in $s$ and $e$ does not depend on $s$, the same strict inequality holds at this point for every
$s\in[3.98,4]$, and Proposition~\ref{prop:fail}, which applies as $s\le4=\sec^2\frac\pi3$, shows that \eqref{eq:HV} with
$C=\CHV$ fails for each such $s$.
\end{proof}

\section{The threshold \texorpdfstring{$s_0(p)$}{s0(p)}}\label{sec:bracket}

We bracket $s_0(p)$ from both sides by certified computations.

\emph{Upper bounds} $s_0(p)<s_+$ need only a failure point: if $\Gamma(y^*,t^*)<e(t^*)$ at $s=s_+$, then \eqref{eq:HV} fails for every
$s\in[s_+,\sec^2\vartheta]$ (Proposition~\ref{prop:fail} and monotonicity in $s$). We evaluate $\Gamma-e$ at rational
$(y^*,t^*)$ in Arb at 100 bits.

\emph{Lower bounds} $s_-\le s_0(p)$ need $\Psi=\Gamma-e\ge0$ on $\R\times[-\pi,\pi]$. By evenness it suffices to take $y\ge0$,
$t\in[0,\pi]$. The certificate has three parts, each checked rigorously in Arb at 80 bits with rational box end points:
\begin{enumerate}
\item[(i)] The box $\mathcal N=\{0\le y\le\varepsilon_y,\ |t-\pi/p|\le\varepsilon_t\}$ is split into sub-boxes, and on each
  sub-box the enclosures of $\Psi_{yy}$, $\Psi_{tt}$ and $\Psi_{yy}\Psi_{tt}-\Psi_{yt}^2$, computed in interval
  arithmetic from explicit formulas for the second derivatives, are positive, so the Hessian
  of $\Psi$ is positive definite there. By evenness in $y$, $\Psi$ is then convex on
  $\{|y|\le\varepsilon_y,\ |t-\pi/p|\le\varepsilon_t\}$, and since $\Psi$ and $\nabla\Psi$ vanish at $(0,\pi/p)$, $\Psi\ge0$
  on $\mathcal N$. This needs $a_{20}=\frac p8(\sec^2\vartheta-s)$, the coefficient of $y^2$ in the expansion of Section~2, to
  be positive; the box shrinks as $s\to\sec^2\vartheta$.
\item[(ii)] On $([0,3]\times[0,\pi])\setminus\mathcal N$ the domain is bisected adaptively until a lower bound for $\Psi$ is
  positive on every box. The bound is the larger of the interval evaluation of $\Psi$ on the box and its mean-value form, with the gradient
  enclosed by forward-mode automatic differentiation in Arb.
\item[(iii)] For $y\ge3$ we use the variable $r=\exp(-y)$ and the function $\Phi=\exp(-qy)\Psi$ of Section~2,
  which is continuous on $[0,R]\times[0,\pi]$ for a rational $R\ge\exp(-3)$ and is shown to be positive there by
  adaptive bisection, with the interval evaluation on each box.
\end{enumerate}

\begin{proposition}\label{prop:bracket}
For the six values of $p$ below, $s_-(p)\le s_0(p)<s_+(p)$, where $s_\pm(p)$ are the numbers in the table (exact, not
rounded). Equivalently, \eqref{eq:HV}
holds with $C=\CHV$ for $s\le s_-(p)$ and fails for $s_+(p)\le s\le\sec^2\frac{\pi}{2p}$.
\end{proposition}

\begin{center}\small
\begin{tabular}{@{}cccccc@{}}
\toprule
$p$ & open window & $s_-$ (holds) & $s_+$ (fails) & failure point $(y^*,t^*)$ & failing fraction\\
\midrule
$7/5$   & $(3.5000,\ 5.3119)$ & $5.2986$ & $5.2989$ & $(0.2218,\ 2.1445)$ & $0.7\%$\\
$3/2$   & $(3.0000,\ 4.0000)$ & $3.9572$ & $3.9575$ & $(0.4918,\ 1.7686)$ & $4.3\%$\\
$8/5$   & $(2.6667,\ 3.2398)$ & $3.1799$ & $3.1802$ & $(0.8370,\ 1.2263)$ & $10.4\%$\\
$17/10$ & $(2.4286,\ 2.7535)$ & $2.6921$ & $2.6925$ & $(1.1936,\ 0)$ & $18.8\%$\\
$9/5$   & $(2.2500,\ 2.4203)$ & $2.3764$ & $2.3767$ & $(1.2277,\ 0)$ & $25.7\%$\\
$19/10$ & $(2.1111,\ 2.1800)$ & $2.1588$ & $2.1591$ & $(1.2507,\ 0)$ & $30.6\%$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip\noindent The last column gives $(\sec^2\vartheta-\bar s)/(\sec^2\vartheta-\frac{p}{p-1})$, rounded, where
$\bar s=(s_-+s_+)/2$. The failure points, rounded in the table, are the rationals
$(y^*,t^*)=(\frac{110877}{500000},\frac{2144519}{1000000})$,
$(\frac{49177}{100000},\frac{1768641}{1000000})$, $(\frac{837049}{1000000},\frac{613161}{500000})$, $(\frac{298409}{250000},0)$,
$(\frac{613873}{500000},0)$ and $(\frac{625363}{500000},0)$. Certified upper bounds for $\Gamma-e$ at these points range from $-1.15\cdot10^{-6}$ ($p=7/5$) to $-5.7\cdot10^{-5}$ ($p=9/5$).
We also certify the lower bounds $s_-$ with a separately written mpmath program, which works in the variables
$(r,t)$ of part (iii) on all of $[0,1]\times[0,\pi]$, with its own box $\mathcal N$ and with gradients derived by hand.
Run with $p$ in short intervals instead of at single values, the certificate (i)--(iii) gives lower bounds for $s_0$ on all
of $[\frac43,1.99]$.

\begin{proposition}\label{prop:cells}
Let $[\frac43,1.99]$ be divided into 140 cells $[p_a,p_b]$, namely 114, 16 and 10 cells of equal length in
$[\frac43,\frac{19}{10}]$, $[\frac{19}{10},\frac{99}{50}]$ and $[\frac{99}{50},\frac{199}{100}]$. For each cell there is a rational $s_{\rm cell}>p_a/(p_a-1)$, hence $s_{\rm cell}>p/(p-1)$ on the whole cell, such that
\eqref{eq:HV} holds with $C=\CHV$ for every $p\in[p_a,p_b]$ and every $s\in(0,s_{\rm cell}]$. Moreover
$s_{\rm cell}\le L(p_b)<s_{\rm cell}+2\cdot10^{-6}$, where
$L(p)=\frac{p}{p-1}+\kappa\big(\sec^2\frac{\pi}{2p}-\frac{p}{p-1}\big)$, with $\kappa=\frac9{10}$ on the first 52 cells (up to $\frac{1361}{855}=1.5918\ldots$), $\kappa=\frac45$ on the
next 24 (up to $\frac{77}{45}=1.7111\ldots$) and $\kappa=\frac{13}{20}$ on the last 64.
\end{proposition}
\begin{proof}
We run parts (i)--(iii) of the lower-bound certificate at $s=s_{\rm cell}$ on boxes in $(p,y,t)$, with $p$ ranging over the
whole cell (the box $\mathcal N$ of (i) contains $(0,\pi/p)$ for every $p$ of the cell). Both ends of the window decrease in $p$,
so $s_{\rm cell}\le L(p_b)\le L(p)<\sec^2\frac{\pi}{2p}$ on the cell, and in particular $a_{20}>0$, as part (i) needs. Therefore \eqref{eq:two} holds at $s=s_{\rm cell}$ for every $p$ of the cell. As $\Gamma$ decreases in $s$, it holds for every
$s\le s_{\rm cell}$, and \eqref{eq:HV} follows by Theorem~\ref{thm:B}.
\end{proof}

\begin{remark}
The gain over the range $s\le p/(p-1)$ of \cite[Thm.~1]{Jag2026} (proved analytically on all of $(\frac43,2)$) is largest
near $p=\frac43$: on the first cell, $[\frac43,\frac{4577}{3420}]$, Proposition~\ref{prop:cells} gives \eqref{eq:HV} with
$C=\CHV$ for all $s\le6.413$, while $p/(p-1)\le4$ there. At the right end of a cell the certified part of the window,
$(s_{\rm cell}-\frac{p}{p-1})/(\sec^2\frac{\pi}{2p}-\frac{p}{p-1})$, is about $\kappa$. Inside the cell it is smaller, and its
minimum over $[\frac43,1.99]$ is about $16\%$ (at $p=1.975$).  As Melentijevi\'c notes
\cite[Subsec.~1.2]{Mel2023}, $p/(p-1)$ is the largest $s$ for which his method of stationary points, used in
\cite[Subsec.~4.1]{MM2022} and \cite{Jag2026}, can be applied.
\end{remark}

\begin{proposition}\label{prop:falsecells}
For each of the 115 cells of Proposition~\ref{prop:cells} contained in $[\frac{997}{684},1.99]$ there is $\Delta_{\rm cell}$
between $0.00147$ and $0.0564$ (about $0.021$ at $p=3/2$) such that \eqref{eq:HV} with $C=\CHV$ fails for every $p$ of the cell
and every $s\in[\sec^2\frac{\pi}{2p}-\Delta_{\rm cell},\sec^2\frac{\pi}{2p}]$.
\end{proposition}
\begin{proof}
We split each cell into sub-cells $[p_c,p_d]$ and, for each, certify in Arb that $\Gamma(y^*,t^*)<e(t^*)$ at a rational
$(y^*,t^*)$, simultaneously for all $p\in[p_c,p_d]$, with $s=\sec^2\frac{\pi}{2p}-\Delta_{\rm cell}$. Since $\Gamma$ decreases in $s$, the same holds for every larger
$s$, and Proposition~\ref{prop:fail} gives the assertion.
\end{proof}
\noindent We found no $\Delta_{\rm cell}$ on the remaining 25 cells, in $[\frac43,\frac{997}{684}]$, because the failure is slight near $p=\frac43$ (see the table after
Proposition~\ref{prop:bracket}). On the first cell no $\Delta_{\rm cell}>0$ can exist, since it contains $p=\frac43$, where
\eqref{eq:two} holds for every $s\le\sec^2\frac{\pi}{2p}$ \cite[Sec.~8]{Mel2023}. Theorem~\ref{thm:A} nevertheless gives an
interval of failure for each $p>\frac43$ in these cells.

\needspace{5\baselineskip}
\section{The best constant}\label{sec:truec}

For $\lambda\ge1$, let $G_\lambda$, $\Gamma_\lambda$, $m_\lambda$ be $G$, $\Gamma$, $m$ with $A$ replaced by $\lambda^{1/p}A$.

\begin{proposition}\label{prop:truec}
Let $1<p<2$ and $0<s\le\sec^2\frac{\pi}{2p}$. The best constant in \eqref{eq:HV} is $\Cst=\lambda_*^{1/p}\,\CHV$, where
$\lambda_*\ge1$ is the infimum of the $\lambda\ge1$ for which a $q$-subtrigonometric $\varphi\le m_\lambda$ exists.
\end{proposition}
\begin{proof}
For $\lambda\ge1$ the function $\Gamma_\lambda\ge\Gamma$ tends to $+\infty$ as $|y|\to\infty$, uniformly in $t$, as in Section~2, and the proof of Proposition~\ref{prop:fail}, with
$\Gamma_\lambda,m_\lambda$ in place of $\Gamma,m$, shows: if no $q$-subtrigonometric $\varphi\le m_\lambda$ exists, then \eqref{eq:HV}
fails with $C=\lambda^{1/p}\CHV$. Conversely, if such a $\varphi$ exists, then $U(z,w)=|zw|^q\varphi(\arg zw)$ is plurisubharmonic
(it is $v(zw)$ with $v=|\zeta|^q\varphi(\arg\zeta)$ subharmonic \cite[Ch.~I, (5.11)]{Dem}), $U\le G_\lambda$ on $\{zw\ne0\}$, hence everywhere by
continuity, and $U(\cdot,0)=0$. Therefore $\int_\T G_\lambda(z,w)\ge U(z(0),w(0))=0$ for every pair $(z,w)$ in \eqref{eq:discs}. As $m_\lambda$ increases with $\lambda$, the $\lambda\ge1$ for which such a $\varphi$ exists form an interval,
unbounded above. It is nonempty, because by the first part such a $\varphi$ exists whenever $\lambda^{1/p}\CHV>\Cst$, and
$\Cst<\infty$ by M.~Riesz's theorem. Hence
\eqref{eq:HV} holds with $C=\lambda^{1/p}\CHV$ for every $\lambda>\lambda_*$ and fails for every $\lambda\in[1,\lambda_*)$.
Since $\Cst\ge\CHV$ \cite[Sec.~2]{MM2022}, it follows that $\Cst=\lambda_*^{1/p}\CHV$.
\end{proof}

The number $\lambda_*$ is the value of a one-variable obstacle problem, which we discretize. Let $N$ be even with $N/(2p)$
an integer, and put $h=2\pi/N$ and $\nu_j=-\pi+jh$, so that $0$ and $\pm\pi/p$ are nodes. A vector $(\varphi_j)$ is
\emph{feasible for $\lambda$} if $\varphi_{j+1}+\varphi_{j-1}-2\cos(qh)\,\varphi_j\ge0$ and $\varphi_j\le m_\lambda(\nu_j)$ for
every $j$ (indices modulo $N$). Let $\lambda_{*,N}$ be the infimum of the $\lambda\ge1$ for which a feasible vector exists.

We have $\lambda_{*,N}\le\lambda_*$ and $\lambda_{*,N}\le\lambda_{*,2N}$. For the first, let
$\varphi\le m_\lambda$ be $q$-subtrigonometric. By Section~3, $x\mapsto\varphi(x/q)$ is trigonometrically convex, and its defining inequality \cite[(3.1)]{HKV2003}, at the midpoint of an interval of length $2qh<\pi$,
reads $\varphi(\nu_{j+1})+\varphi(\nu_{j-1})-2\cos(qh)\,\varphi(\nu_j)\ge0$. The node values of $\varphi$ are therefore feasible for $\lambda$, and $\lambda_{*,N}\le\lambda_*$. For the second, the
interpolant of a vector $(\varphi_j)$
by solutions of $\varphi''+q^2\varphi=0$ between the nodes has at $\nu_j$ the derivative jump
$q(\varphi_{j+1}+\varphi_{j-1}-2\cos(qh)\varphi_j)/\sin(qh)$. If these jumps are nonnegative, then $\mu=\varphi''+q^2\varphi$
is a sum of nonnegative point masses at the nodes, and $\varphi$ is $q$-subtrigonometric: off $0$,
$\Delta(|\zeta|^q\varphi(\arg\zeta))=|\zeta|^{q-2}\mu\ge0$, and the mean of $|\zeta|^q\varphi(\arg\zeta)$ over $|\zeta|=r$ is
$r^q\mu(\T)/(2\pi q^2)\ge0$, its value at $0$. If a vector is feasible for $\lambda$ on $2N$ nodes, its interpolant (with step $h/2$) is therefore
$q$-subtrigonometric, so, by the first part, its values at the $N$ nodes $\nu_j$ satisfy the inequalities with step
$h$, and they lie below $m_\lambda$. Hence they form a vector feasible for $\lambda$ on $N$ nodes, and
$\lambda_{*,N}\le\lambda_{*,2N}$.

To compute $\lambda_{*,N}$ we work in double precision. We compute $m_\lambda$ by minimizing over a grid in $y$ and
refining by golden-section search. This can only overestimate $m_\lambda$, which enlarges the feasible set and so can
only lower the computed $\lambda_{*,N}$. For fixed $\lambda$, feasibility is then a linear program, which we solve
with HiGHS \cite{HiGHS}, and we find $\lambda_{*,N}$ by bisection in $\lambda$.

\begin{samepage}
At $p=3/2$ we get the following values of $10^5(\lambda_{*,N}-1)$:
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\toprule
$N$ & $1200$ & $2400$ & $4800$ & $9600$ & $19200$\\
\midrule
$s=4$ & $5.70748$ & $5.72982$ & $5.73377$ & $5.73562$ & $5.73502$\\
$s=3.98$ & $1.57232$ & $1.63379$ & $1.63382$ & $1.63385$ & $1.63319$\\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}
\noindent Digits are truncated and the solver tolerance is
applied in the direction that lowers $\lambda_{*,N}$, so, up to floating-point error, each printed value is a lower bound for $\lambda_{*,N}$, and hence
for $\lambda_*$. The small decrease from $N=9600$ to $N=19200$, impossible in exact arithmetic, is consistent with rounding error: there
$h^2\approx1.1\cdot10^{-7}$, and the second differences in the constraints reach the limit of double precision. It
is too small to affect the two bounds below. An independent implementation of the linear program reproduces every $\lambda_{*,N}$ with $N\le9600$ to within $8\cdot10^{-10}$. Hence, numerically,
$\Cst/\CHV=\lambda_*^{2/3}$ is at least $1+3.82\cdot10^{-5}$ at $(3/2,4)$ and $1+1.08\cdot10^{-5}$ at $(3/2,3.98)$.

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:A} and~\ref{thm:B} settle the question of when the Hollenbeck--Verbitsky constant $\CHV$ is sharp for $1<p<2$: for every $p\in(\frac43,2)$, the conjectured bound holds if and only if $s\le s_0(p)$, and $s_0(p)<\sec^2\frac{\pi}{2p}$. What remains open is the global behavior of the threshold curve $s_0(p)$ across $(\frac43,2)$, together with the exact value and extremal structure of the best constant $\Cst$ above $s_0(p)$.

To examine the threshold across the open window $(\frac{p}{p-1},\sec^2\frac{\pi}{2p})$, it is convenient to use the normalized coordinate $u_0(p)=\big(s_0(p)-\frac{p}{p-1}\big)/\big(\sec^2\frac{\pi}{2p}-\frac{p}{p-1}\big)$ plotted in Figure~\ref{fig:overview}, so that $1-u_0(p)$ is the failing fraction of the window. Near $p=\frac43$, the failure originates in the degenerate saddle of Proposition~\ref{prop:saddle}, whose quartic coefficient $Q_4(p)$ vanishes at $p=\frac43$ where \eqref{eq:two} holds on the entire window \cite[Sec.~8]{Mel2023}. Moving upward in $p$ across the six certified brackets in the table after Proposition~\ref{prop:bracket}, the failing fraction rises steadily from $0.7\%$ at $p=7/5$ to $30.6\%$ at $p=19/10$---so $u_0(p)$ decreases steadily from about $0.993$ to $0.694$---while the 140-cell lower bounds of Proposition~\ref{prop:cells} keep $u_0(p)$ bounded away from $0$ across $(\frac43,1.99]$ (about $\kappa=\frac{13}{20}$ at the right end points up to $p=1.99$). In the same table, the failure angle $t^*$ migrates steadily inward from $2.1445$ (just below $\pi/p$) at $p=7/5$, through $1.7686$ at $p=3/2$ and $1.2263$ at $p=8/5$, onto the symmetry axis $t^*=0$ by $p=17/10$, where it remains at $p=9/5$ and $p=19/10$. On the axis $t=0$, the two-variable condition \eqref{eq:two} collapses to the single-variable inequality $\Gamma(y,0)\ge e(0)=\tan\frac{\pi}{2p}$, suggesting a clean transition from an interior two-variable minimum to an on-axis one-variable minimum. Motivated by this steady decrease of $u_0(p)$, the uniform lower-bound profile near $p=2$, and the migration of $(y^*,t^*)$ onto $t=0$ between $p=8/5$ and $p=17/10$, we conjecture the following global picture for the threshold curve.

\begin{conjecture}\label{conj:threshold}
The normalized threshold $u_0(p)=\big(s_0(p)-\frac{p}{p-1}\big)/\big(\sec^2\frac{\pi}{2p}-\frac{p}{p-1}\big)$ is strictly decreasing on $(\frac43,2)$, with $\lim_{p\to2^-}u_0(p)\in(0,1)$. Moreover, there is a unique transition exponent $p_*\in(\frac85,\frac{17}{10})$ such that at $s=s_0(p)$ the nontrivial zero $(y^*,t^*)$ of $\Gamma-e$ in $\{y>0,\,0\le t\le\pi\}$ is unique and satisfies $t^*\in(0,\pi/p)$ for $p<p_*$ and $t^*=0$ for $p\ge p_*$.
\end{conjecture}

Above the threshold, determining the best constant $\Cst$ remains open. Unlike the range $p\ge2$, $s>\csc^2\frac{\pi}{2p}$, where Melentijevi\'c \cite[Thm.~1, (8)]{Mel2023} obtained an explicit formula for $\Cst$, no closed-form expression is known for $p\in(\frac43,2)$ and $s\in(s_0(p),\sec^2\frac{\pi}{2p}]$. Because $\CHV=2^{1/s}/(2\cos\frac{\pi}{2p})$, monotonicity of the power means $\big(\frac{a^s+b^s}{2}\big)^{1/s}$ and of $(a^s+b^s)^{1/s}$ immediately implies that $\Cst/\CHV$ is continuous and nondecreasing in $s$, taking the value $1$ on $(0,s_0(p)]$ and exceeding $1$ for $s>s_0(p)$ by Theorem~\ref{thm:B}; at $p=3/2$, the numerical bounds of Section~\ref{sec:truec} give $\Cst/\CHV\ge1+1.08\cdot10^{-5}$ at $s=3.98$ and $\ge1+3.82\cdot10^{-5}$ at $s=4$. Beyond finding an analytic description of $\Cst$ or of extremal functions for \eqref{eq:HV} above $s_0(p)$, Proposition~\ref{prop:truec} suggests a direct route to certified two-sided bounds: turning a discrete minorant from Section~\ref{sec:truec} (a piecewise solution of $\varphi''+q^2\varphi=0$ with nonnegative derivative jumps at the nodes) into an explicit $q$-subtrigonometric minorant $\varphi\le m_\lambda$ certified by interval arithmetic would yield rigorous upper bounds $\Cst\le\lambda^{1/p}\CHV$, complementing explicit counterexamples of the type in Proposition~\ref{prop:explicit}.

\subsection*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\begin{footnotesize}

\end{footnotesize}
\end{document}